\documentclass[11pt,a4paper]{article}
\ifdefined\pdftrailerid\pdftrailerid{}\fi
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage{amsmath,amssymb,amsthm,mathtools,microtype}
\usepackage[margin=28mm,top=25mm,bottom=26mm]{geometry}
\usepackage{xcolor,needspace}
\definecolor{ink}{HTML}{194560}
\usepackage[unicode,colorlinks,linkcolor=ink,citecolor=ink,urlcolor=ink,
pdftitle={Short factors in convolutions over densely divisible moduli},
pdfauthor={Brice Pouly}]{hyperref}
\allowdisplaybreaks[1]
\newtheorem{thm}{Theorem}[section]
\newtheorem{lem}[thm]{Lemma}
\newtheorem{prop}[thm]{Proposition}
\newtheorem{cor}[thm]{Corollary}
\numberwithin{equation}{section}
\newcommand{\R}{\mathbb R}
\newcommand{\ind}{\mathbf 1}
\newcommand{\eps}{\varepsilon}
\newcommand{\subsect}[1]{\par\Needspace{3.5\baselineskip}\medskip\noindent\textbf{#1.}\enspace}
\newcommand{\arp}[1]{\href{https://arxiv.org/abs/#1}{arXiv:#1}}
\newcommand{\doi}[1]{\href{https://doi.org/#1}{\texttt{#1}}}

\newcommand{\dd}{\,\mathrm d}
\newcommand{\ph}{\varphi}
\newcommand{\E}{\mathbb E}
\newcommand{\ZZ}{\mathbb Z}
\newcommand{\PP}{\mathbb P}
\newcommand{\NN}{\mathbb N}
\newcommand{\cD}{\mathcal D}

\newcommand{\cS}{\mathcal S}

\newcommand{\ab}[1]{\left|#1\right|}
\newcommand{\gap}{\mathrel{\prec}}

\newcommand{\cE}{\mathcal E}

\newcommand{\cU}{\mathcal U}

\newcommand{\avq}{\mathop{\rm Av}\nolimits}
\newcommand{\usum}{\sideset{}{^*}\sum}
\makeatletter
\renewcommand*\l@section{\vskip4.4pt\@dottedtocline{1}{0pt}{1.8em}}
\makeatother
\begin{document}
\begin{center}
{\LARGE\bfseries Short factors in convolutions\\[3pt]
over densely divisible moduli\par}
\vspace{12pt}
{\large Brice Pouly\par}
\vspace{5pt}
{\small Research and writing with substantial assistance from OpenAI language models.\par}
\end{center}

\begin{abstract}
Let $NM=x$. We prove a Bombieri--Vinogradov estimate for
convolutions of two divisor-bounded sequences of lengths $N,M$
with a Siegel--Walfisz condition on either sequence. We take
the maximum over reduced residue classes separately for each
modulus. We can take $N,M\ge x^\eps$ for any fixed $0<\eps\le1/2$
and sum over all $x^h$-smooth moduli up to $x^{1/2+h}$,
where $h>0$ depends on $\eps$. For $\eps=1/4,1/5,1/7$ one can
take $h=0.00022,0.0001,0.000015$, respectively.

More generally, we require divisors in short multiplicative
intervals, with a similar condition on successive quotients.
For $N,M\ge x^{1/3}$ we reach level $0.5002$ for all moduli
with ratios of consecutive divisors at most $x^{1/600}$.
Subtracting the contribution of characters of small conductor
gives a power saving for arbitrary coefficients of the same size.

After dispersion we have sums on four progressions with
possibly unrelated multipliers. We open the copies of one
progression together, take differences on the integers, and
return to residue classes before opening the next progression.
At comparable lengths we use an earlier estimate for a sum over
primitive characters in one factor of the modulus.

We allow polynomial congruences of bounded degree with content
coprime to the modulus, chosen separately for each modulus.
For the convolutions above with $N=x^\nu\le M$ and $\nu$
fixed, we can include classes of gcd at most $G$ with the
modulus. After removing conductors up to $x^\kappa$ for
sufficiently small fixed $\kappa>0$, a uniform power saving
holds precisely when $G\le Nx^{-\delta}$ for some fixed
$\delta>0$.
\end{abstract}
\tableofcontents
\clearpage
\section{How short can one factor be?}\label{sec:short}

Take five intervals in $(x^{1/5},2x^{1/5}]$ and count products of
one integer from each interval in a reduced residue class.
Suppose the modulus is slightly larger than $\sqrt x$. Can we
replace the count by its average over the reduced classes with a
small total error, if the class is chosen after the modulus?
Can we put prime weights on all five intervals?

For smooth moduli we give an affirmative answer with a logarithmic
saving of any order. We can even replace four of the intervals
by one arbitrary sequence of length $x^{4/5}$, subject to a
divisor bound. We measure the error on the scale $x$ after
summation over moduli. With short subintervals or signed
weights the main term may itself vanish. Any fixed positive lower bound on the shorter exponent will do
if we adjust the moduli.

\subsect{Convolutions}
Write $n\sim N$ for $N<n\le 2N$. Let $\alpha,\beta$ be complex
sequences supported on $n\sim N$, $m\sim M$, with $NM=x$.
Assume
\[
           |\alpha_n|\le \tau(n)^B(\log x)^B,\qquad
           |\beta_m|\le \tau(m)^B(\log x)^B
\]
for a fixed $B$, where $\tau$ is the divisor function. We write
$*$ for Dirichlet convolution and use
\[
  \Delta(f;\ell,a)=
     \sum_j f(j)\left(\ind_{j\equiv a\bmod\ell}
                    -\frac{\ind_{(j,\ell)=1}}{\ph(\ell)}\right)
                    \quad ((a,\ell)=1).
\]
The Siegel--Walfisz condition on $\alpha$ means that for some
fixed $B_1$ and every $A>0$,
\begin{equation}\label{eq:sw}
 \max_{(a,v)=1}\ab{\Delta(\alpha\ind_{(\cdot,d)=1};v,a)}
        \ll_A \tau(dv)^{B_1}N(\log x)^{-A}
                     \qquad(d,v\ge1).
\end{equation}
Use the same convention for $\beta$ with $M$ in place of $N$.
An integer is $y$-smooth if every prime divisor is at most $y$.
We write $P^+(\ell)$ for the largest prime divisor and set $P^+(1)=1$.

\begin{thm}\label{th:main}
Suppose either $\alpha$ or $\beta$ satisfies \eqref{eq:sw}.
For each row of the table
\[
\begin{array}{c|c}
 \text{lower bound on }\min(N,M)&h\\ \hline
 x^{0.24}&0.00022\\
 x^{1/5}&0.00010\\
 x^{1/7}&0.000015\\
 x^{1/10}&0.00000125
\end{array}
\]
and every $A>0$ we have
\begin{equation}\label{eq:main}
     \sum_{\substack{\ell\le x^{1/2+h}\\ P^+(\ell)\le x^h}}
               \max_{(a,\ell)=1} |\Delta(\alpha*\beta;\ell,a)|
                           \ll_A x(\log x)^{-A}.
\end{equation}
For every fixed $0<\eps<1/2$ there is an $h=h(\eps)>0$
such that \eqref{eq:main} holds for $N,M\ge x^\eps$.
\end{thm}

For the opening example, keep the first interval on its own.
Its indicator satisfies \eqref{eq:sw} by inclusion-exclusion.
The same is true with a prime indicator by Siegel--Walfisz
\cite[Chapter~5]{IK}. Indeed moduli $v$ larger than a suitable
power of $\log x$ are covered by counting integers, and
excluding primes dividing $d$ costs at most $\omega(d)$ terms,
where $\omega$ counts distinct prime factors. The product of
the other four variables has divisor-bounded coefficients.
Split it into the four intervals $(2^j x^{4/5},2^{j+1}x^{4/5}]$,
$0\le j<4$. Use the theorem below in base $2^j x$.
The threshold there is strictly less than $1/5$ at $h=0.0001$,
so the change of base is harmless for large $x$.

For fixed $h$ the smooth moduli have positive limiting density
$\rho((1/2+h)/h)$ in any fixed final proportion of the interval
of summation, by the Dickman limit, see e.g.\ \cite{Gor}.
Here $\rho$ is the Dickman function. These densities are very
small. The interest in \eqref{eq:main} lies in the range of
convolutions and the position of the maximum.

\subsect{A power saving}
Write $f(\chi)$ for the conductor of a Dirichlet character,
extended by zero off the units. To remove \eqref{eq:sw}, put
\[
 U_L(j;\ell,a)=\ind_{j\equiv a\bmod\ell}
   -\frac1{\ph(\ell)}
       \sum_{\substack{\chi\bmod\ell\\ f(\chi)\le L}}
                    \overline{\chi(a)}\chi(j),\qquad
 \cE_L(F;\ell)=\max_{(a,\ell)=1}\ab{\sum_j F(j)U_L(j;\ell,a)} .
\]
Thus $\cE_1(F;\ell)$ is the maximum of $|\Delta(F;\ell,a)|$.
For this subtraction see Drappeau \cite[(3.1)]{DrapFriable},
\cite[(5.1)]{Drap} and Pascadi \cite[(6.8)]{PLevel}.

\subsect{Successive choices of divisors}
To see which moduli we can use, start with the simpler
condition of having a divisor in every $[T/y,T]$ for
$1\le T\le\ell$. This says that the ratios of consecutive
divisors are at most $y$. We will sometimes need to make
a second choice, now among divisors of the quotient, and
so on.

We use the one-sided definition of Sarajian and Weingartner
\cite[\S1.1]{SarW}. Put $D_{0,y}=\mathbb N_{\ge1}$ for $y\ge1$.
For $s\ge1$ let $D_{s,y}$ consist of the integers $\ell$ such
that for each $1\le T\le\ell$ we can choose
\[
             q\mid\ell,\qquad T/y\le q\le T,\qquad
                   \ell/q\in D_{s-1,y}.
\]
Indeed, reversing the ordered list by $q\mapsto\ell/q$ gives
their condition on the gaps between divisors in $D_{s-1,y}$,
including both endpoints. These sets decrease with $s$ and
increase with $y$. For $s=1,2$ this is also the definition in
\cite[Definition~2.1]{Polymath}. From $s=3$ onwards Polymath
imposes additional conditions on the two factors. Every
$y$-smooth integer belongs to $D_{s,y}$ for each $s$, by
taking initial products of primes with multiplicity and
using induction on $s$.

We allow more room for the choices after the first one.
For positive $h,w$ and an integer $s\ge1$, let
$\cD_s(x,h,w)$ consist of $\ell\le x^{1/2+h}$ satisfying
\begin{equation}\label{eq:dense}
 \forall\,1\le T\le\ell,\qquad
 \exists\,q\mid\ell,\qquad Tx^{-w}\le q\le T,\qquad
                   \ell/q\in D_{s-1,x^{32w}} .
\end{equation}
For $s=1$ the only condition besides size is that the
ratios of consecutive divisors are at most $x^w$.

\begin{thm}\label{th:proj}
Fix an integer $s\ge1$ and real numbers
\begin{equation}\label{eq:hw}
  0<h\le0.00022,\qquad
       h\le w\le\min(0.00247-4.01h,\,0.02275-101h).
\end{equation}
Set $g=4.01h+w$, $B_s=4^{s+1}g$, $W_s=4-2^{2-s}$ and
\begin{equation}\label{eq:threshold}
  a_1=1/4+130h+33w,\qquad
  a_s=\frac{1/2+W_s B_s+(32s-31)w+3h}{s+1}+0.1h
                       \quad (s\ge2).
\end{equation}
Suppose $N,M\ge x^{a_s}$. For every sufficiently small
fixed $\kappa>0$ there is a $\xi>0$ such that
\begin{equation}\label{eq:proj}
           \sum_{\ell\in\cD_s(x,h,w)}
               \cE_{x^\kappa}(\alpha*\beta;\ell)\ll x^{1-\xi}.
\end{equation}
If one sequence satisfies \eqref{eq:sw}, then
\eqref{eq:main} holds with the sum over $\cD_s(x,h,w)$.
\end{thm}

The constants can depend on $s,h,w,B$ and, where applicable,
$\kappa$ and the constants in \eqref{eq:sw}. The choices of
exponents are uniform in the sequences under these bounds.

For example, with $s=1$ the pairs
$(h,w)=(0.0002,1/600),(0.00022,1/2000)$ give
$a_1=0.331,0.2951$ respectively. For $w=h$ take
$s=2,2,3,5$ in order in the table of Theorem~\ref{th:main}.
The thresholds rounded up to six decimals are
$0.239870,0.199941,0.142091,0.099928$. In general first fix
$s$ with $1/(2s+2)<\eps$, then decrease $h=w$.

\subsect{The number of moduli}
Put $Y=x^{1/2+h}$. Up to $Y$ the family in \eqref{eq:dense}
contains $D_{s,x^w}$ and is contained in $D_{s,x^{32w}}$.
By \cite[Theorem~1 and Table~1]{SarW},
\[
          \#\cD_s(x,h,w)\asymp_s Yw^{\lambda_{1/s}},
\]
where the exponents $\lambda_{1/s}$ for $s=1,2,3,5$ are
$1,2.46206\ldots,4.20605\ldots,8.27925\ldots$, respectively.
For fixed $h,w$ the same order of magnitude holds on
$(\sqrt x,Y]$ for sufficiently large $x$. The constants in
this count can be taken independently of $h,w$. The analytic
savings in Theorem~\ref{th:proj} require them to be fixed.

One can see directly why large primes are possible.
If $m$ is $y$-smooth and $\pi$ is prime with $m\ge\pi^s$,
then $\pi m\in D_{s,y}$. Use induction starting at $s=0$.
For $T\ge\pi$ take $\pi$ times a divisor of $m$ in
$[T/(\pi y),T/\pi]$, leaving a smooth quotient. For $T<\pi$,
take a divisor $q$ of $m$ in $[T/y,T]$. Then $m/q\ge\pi^{s-1}$
and induction applies to $\pi m/q$.

\subsect{Relation to distribution conjectures}
The generalized Elliott--Halberstam conjecture, in the form
of \cite[Claim~2.6]{GEH}, uses the same class of coefficients
and the same maximum, for all moduli up to a given level.
There the coefficients are real, which suffices by splitting
real and imaginary parts, and $NM\asymp x$ is allowed.
Its prime analogue goes back to Elliott and Halberstam
\cite{EH}. Below the square root, the large sieve applies to
these convolutions under \eqref{eq:sw}. For primes this is the
setting of the Bombieri--Vinogradov theorem
\cite{Bomb,Vino,IK}. Two restrictions remain in our result.
We impose factorization conditions, and the gain above $1/2$
decreases as we shorten one factor. In particular we do not
obtain a single level above $1/2$ for all $\eps>0$.

Zhang \cite{Zhang}, Polymath \cite{Polymath} and Stadlmann
\cite{Stad} obtained estimates with a larger excess over $1/2$
for smooth moduli, in settings that allow one to prescribe
compatible classes. See also the uses of dense divisibility
in \cite[(2.5), Propositions~2.16 and 2.18]{OpenGaps} and the refinement in \cite{Nied}.
For instance, in \cite[Proposition~1]{Stad} the residue $a$
is common to the sum over moduli. This allows different
residues at different primes by the Chinese remainder theorem.
In \eqref{eq:main}, two moduli with a common prime may require
different residues even at that prime.

For a common integer $a$, very short factors are possible
without a factorization hypothesis on the moduli. See Fouvry
and Radziwi\l\l\ \cite{FRunbalanced} and Pascadi
\cite[Corollary~1.4 and the comparisons following it]{PascadiFractions}.
For fixed $a$, the latter reaches $Q\le x^{207/389-\eps}N^{-468/389}$
for $\exp((\log x)^\eps)\le N$ with the short factor satisfying
Siegel--Walfisz. For the use of products of primes in sieve
decompositions with a fixed class see also Li \cite[\S4]{Li}.

With the maximum inside the sum, Maynard \cite[Propositions~5.1 and 5.2]{May}
proves Type II estimates extending towards shorter factors for
moduli in two or three dyadic ranges. Myung
\cite[Theorem~1.4 and Corollary~1.5]{Myung} gives estimates
with four and three factors approaching the exponents $1/4$
and $1/3$, respectively, as the excess tends to zero.
His Theorem~1.6 for primes gives level $0.501$ for
$x^{0.00006}$-smooth moduli. The earlier work \cite{Bal,Div}
concerns arbitrary classes at comparable lengths. In particular
\cite{Div} gives an estimate for primes at level $0.50001$ on
a family of lower density exceeding $0.43$. Here the aim is
to treat all the indicated lengths on one family of moduli.
We use \cite[Proposition~2.2]{Div} in Section~\ref{sec:centre}.
The estimates for the short factor in
Proposition~\ref{prop:short} below are independent of that input.

\subsect{How the short length enters}
Write the modulus as $qr$. The Cauchy--Schwarz inequality
in $q$ and the long variable gives a common modulus $p$,
typically $q$. We take $q$ slightly shorter than the short
variable, so the latter runs through a progression with only
a small power of $x$ terms. Its initial residue is a multiple
of a parameter $w\bmod p$. After two more squares we have
four such progressions. A complete sum in $w$ has a reciprocal
phase. The four multipliers of $w$ can be unrelated. Section~\ref{sec:returns}
shows how to remove short periods from these progressions
while retaining cancellation in the reciprocal phase.
Sections~\ref{sec:dispersion}--\ref{sec:counts} explain where
the periods come from and how to reduce their number.

Section~\ref{sec:functions} applies the result to the M\"obius,
Liouville and von Mangoldt functions. We then allow the class
condition to be a polynomial congruence with multiple roots.
For general convolutions a nonunit class imposes
a second length restriction. If the class has gcd $d$ with
the modulus, the shorter sequence may effectively have length
only $N/d$. Sections~\ref{sec:roots} and \ref{sec:size} quantify
this effect and give matching examples up to powers of $\log x$
when $d$ is close to $N$.

\section{A factorization for a given short length}\label{sec:example}

Here is the estimate that we use away from the centre. It does
not require smoothness. Throughout, $U\gap V$ means that
$U\ll Vx^{-b}$ for some fixed $b>0$. We call $b$ a margin.
All powers implicit in $x^{o(1)}$ tend to zero with the margins
and the number of factors fixed.

\begin{prop}\label{prop:short}
Let $s\ge1$ be fixed. Take
\[
  Q\ge1,\qquad 1\le E=R_1\le\cdots\le R_s=D,\qquad
  R=R_1\cdots R_s,\qquad x^{0.49}\le QR\le x^{0.51}.
\]
Put
\[
       K=N/Q,\qquad Z=\max(1,(QR)^2/x).
\]
Assume $Z\gap K$ and one of the following sets of conditions.
\begin{align}
 s=1,\quad & Z^2K\gap R,\qquad
                 (ZK)^{64}\big(R/N+Q^{-1/2}\big)\gap1 ,
                                                        \label{eq:one}\\
 s\ge2,\quad & (ZK)^2 E\gap D,\qquad
                 (ZK)^{2L_s}\gap Q,\qquad
                 (ZK)^{2^{2-i}L_s}R_i\gap N\quad(1\le i\le s),
                                                        \label{eq:several}
\end{align}
where $L_s=4^{s+1}$.
For the two sequences of Section~\ref{sec:short} with only the
size conditions, for all sufficiently small fixed $\kappa>0$
and some $\xi>0$, one has
\begin{equation}\label{eq:short}
   \sum_{q\sim Q}\ \sum_{r_1\sim R_1,\ldots,r_s\sim R_s}
        \cE_{x^\kappa}(\alpha*\beta;qr_1\cdots r_s)
                                  \ll x^{1-\xi}.
\end{equation}
The choices of $\kappa$ and $\xi$ may depend on $s$ and the
margins, and $\xi$ may depend on $\kappa$. If either sequence
satisfies \eqref{eq:sw}, one can take $\kappa=0$ at the cost of
replacing the right hand side by $O_A(x(\log x)^{-A})$.
\end{prop}

Dyadic ranges at the lower end may also include the integer
one. We use $u\asymp U$ when we allow constant multiples on
both sides of a range. Such constants make no difference here.
Even the factors $r_i$ can all be prime, since the terms on
the left are nonnegative.

\subsect{A fifth and a seventh}
For $N=x^{1/5}$ take
\[
      Q=x^{0.19975},\qquad R_1=x^{0.134},\qquad R_2=x^{0.16635}.
\]
Then $QR=x^{0.5001}$, $K=x^{0.00025}$ and $Z=x^{0.0002}$.
The successive costs at $R_1,R_2$ in
\eqref{eq:several} have exponents
$128\cdot0.00045=0.0576$ and $64\cdot0.00045=0.0288$.
We have
\[
 \begin{aligned}
  0.0576&<0.19975,& 0.134+0.0576&<0.2,\\
  0.16635+0.0288&<0.2,& 0.16635-0.134&>2\cdot0.00045.
 \end{aligned}
\]
For $N=x^{1/7}$ take instead
\[
 Q=Nx^{-0.00004},\quad R_1=x^{0.105},\quad R_3=x^{0.132},
 \qquad R_2=\frac{x^{0.500015}}{QR_1R_3}.
\]
Then $R_2=x^{0.12019\ldots}$. We now pay the exponents
$512\cdot0.00007=0.03584$, $0.01792$ and $0.00896$,
respectively. Adding each cost to the exponent of the
corresponding factor gives less than $1/7$, with the largest
sum at $R_3$. The other conditions follow directly.
Section~\ref{sec:lengths} will allow a range of choices so
as to cover every modulus in the desired set.

\subsect{Why a factorization helps}
In the first example, the common modulus in the dispersion
method will typically have size $x^{0.19975}$. We can hope
to sum completely modulo this integer in a variable of length
$x^{0.2}$. But we also have four periodic weights, two from
each side of a square. Each can have period as large as
$x^{0.30035}$. We need to reduce the periods before we can
afford to difference with them as shifts.

In general the four variables will be called $t,t',u,v$.
They divide four instances of $r_1\cdots r_s$ in
\eqref{eq:short}. Each variable indexes one progression.
The table shows how many factors of a period remain after
imposing a congruence before each of two applications of
Cauchy--Schwarz, when $s\ge2$.
\[
 \begin{array}{c|c|c|c}
       &\text{initially}&\text{after the first congruence}
                          &\text{after the second}\\ \hline
  t,t'\text{ (each)}&s&1&1\\
  u&s&s&s-1\\
  v&s&s&s
 \end{array}
\]
The table is read from the final expression. In the actual
expansion $v$ first occurs at the first square and $t'$ at
the second. The first congruence lets us omit the factors
coming from $r_1,\ldots,r_{s-1}$ in the first row. The second
lets us omit the factor coming from $r_1$ in the second row.
We can keep one period of size at most $O(E)$ in the last row
and take differences for the other $2s$ periods. The price
is a $2^{2s}$-th root on the complete sum. We need to
keep track of the rank at which each difference is taken.
This accounts for the different exponents on $ZK$ in
\eqref{eq:several}. For $s=1$ we dispense with both congruences
and use four differences.

\section{Returning to residue classes between progressions}\label{sec:returns}

We isolate the estimate used after the two squares.
Write $e(z)=\exp(2\pi i z)$, $e_p(z)=e(z/p)$, with fractions
inside $e_p$ evaluated using modular inverses. Here and below
$p$ can be composite. Write
\[
          p_*=\prod_{\substack{\pi^j\parallel p\\j\ge2}}\pi^j
\]
for the powerful part, with $\pi$ ranging over primes.
Averages denoted by $\E_w$ in this section are over all $p$
residues. Define
\[
          W(w)=\ind_{(w,p)=1} e_p(c/w).
\]
In this expression and analogous ones an indicator requiring
invertibility sets the term equal to zero when the inverse
does not exist.

\begin{lem}\label{lem:return}
Let $p\gap N$, $D\gap N$. All sizes are bounded by fixed powers
of $x$. For $1\le i\le m$ let
\[
  G_i(w)=\frac pN\sum_{n\equiv b_i w\bmod p}
       \psi_i(n/N)\prod_{j=1}^{s_i} V_{ij}(n)
\]
where $b_i$ is a unit modulo $p$ and each $V_{ij}$ is bounded
in modulus by one and periodic of period $d_{ij}\le D$
coprime to $p$. The $\psi_i$ are smooth with fixed compact
support and bounded derivatives of each order. The integers
$m,s_i\ge1$ are fixed. Put $J=\sum_i s_i$, and enumerate the
periods $d_1,\ldots,d_J$ in order, first by $i$, then by $j$.
Then
\begin{equation}\label{eq:return}
 \ab{\E_w W(w)\prod_{i=1}^m G_i(w)}
 \ll x^{o(1)}\left\{\sum_{l=1}^J
 \left(\frac{d_l}N\right)^{1/2^l}+
 \left(\frac{p_*(c,p)}p\right)^{1/2^{J+1}}\right\}.
\end{equation}
For $J\ge2$ the same left hand side is also
\begin{equation}\label{eq:leave}
 \ll x^{o(1)}\left\{\sum_{l=1}^{J-1}
 \left(\frac{d_l}N\right)^{1/2^l}+
 \left[p_*(c,p)\left(\frac1p+\frac{d_J}N\right)\right]^{1/2^J}\right\}.
\end{equation}
The $b_i$ can be chosen independently, and there is no
coprimality requirement between any two periods.
\end{lem}

We use van der Corput differencing with shifts divisible by
a part of the modulus, as in \cite{HBhybrid,Irv,WuXi}.
There is an ordering issue. Opening one progression will
produce copies of every other progression. Consider for
example $m=2$, $s_1=s_2=1$. A shift $d_{11}h$ in the first
integer becomes a shift $a=d_{11}h/b_1$ of $w$ modulo $p$.
The remaining pair $G_2(w+a)\overline{G_2(w)}$ involves
integers with difference $v\equiv b_2 a\bmod p$. We have
$O(N/p)$ possible $v$. For each of them we have a single
periodic weight $V_{21}(n+v)\overline{V_{21}(n)}$ of period
$d_{21}$. The factor $p/N$ in the normalization of the second
copy pays for the choices of $v$. This works however large
the least representative of $b_2/b_1$ may be.

\begin{proof}
We first show that we can repeat this operation even when
there are many copies with the same multiplier.

\subsect{Opening one group}
Suppose that $G_i$ now occurs $b$ times, possibly conjugated
and translated by $c_\mu\bmod p$, $1\le\mu\le b$, where
$b\le 2^J$. Write $U(w)$ for everything else in the average,
a bounded function. Write the integers as $n+v_\mu$, where
\[
  v_1=0,\qquad v_\mu\equiv b_i(c_\mu-c_1)\bmod p,\qquad
                   |v_\mu|\ll N .
\]
Then $w=n/b_i-c_1\bmod p$. The average becomes $(p/N)^{b-1}$
times a sum over $O((N/p)^{b-1})$ lists of the expressions
\begin{equation}\label{eq:open}
       \frac1N\sum_{n\in\ZZ}\Psi(n/N)
             U(n/b_i-c_1)\prod_{j=1}^{s_i}V_j(n).
\end{equation}
Here $V_j$ is a product of translates of $V_{ij}$ and its
conjugate. The period is still $d_{ij}$. The smooth weight is
also a product of translates, by amounts $v_\mu/N$ in bounded
intervals. Thus all support and derivative bounds are uniform.
We can take a supremum over the lists.

\subsect{Removing the periods}
For a factor $V$ of period $d=d_l$ at step $l$
in \eqref{eq:open} let $F$ denote the rest, including the
weight. Put $L_l=\lfloor N/d_l\rfloor$. Translating by $dh$
with $1\le h\le L_l$, averaging
and applying Cauchy--Schwarz in $n$ gives
\begin{equation}\label{eq:diff}
 \ab{\frac1N\sum_n V(n)F(n)}^2
  \ll \E_{h,h'}\ab{\frac1N\sum_n F(n+d(h-h'))\overline{F(n)}} .
\end{equation}
Indeed, the average of $F(n+dh)$ is supported in an interval
of length $O(N)$. We can sum over all integers again when we
expand its square. In particular no new sharp cutoff occurs.
The other periods still work, and the smooth weight satisfies
the same type of bounds. On $U$ we have made the change
\[
          U(w)\longmapsto D_a U(w)=U(w+a)\overline{U(w)},
             \qquad a=d(h-h')/b_i\bmod p .
\]
Iterate for the periods of this group. Each time we square,
we can move the square through the previous averages by convexity.
The pairs $(h,h')$ are independent.

\subsect{Passing back to the common modulus}
After the last period of the group has been removed the
resulting sum takes the form
\begin{align*}
 \frac1N\sum_n \Psi_1(n/N)U_1(n/b_i-c_1)
  =\left(\int_{\R}\Psi_1(y)\dd y\right)\E_w U_1(w)+O_A(x^{-A}).
\end{align*}
This follows by Poisson summation in each residue class since
$N/p$ exceeds a fixed power of $x$. In particular, $U_1$ is
a product of differences of $W$ and copies of the original
$G_{i'}$ for $i'>i$, with translations and conjugations.
The lists $v_\mu$ enter neither $U_1$ nor the shifts $a$.
The preceding supremum over lists therefore does not change
this average.

For \eqref{eq:return} take $r=J$ differences. For
\eqref{eq:leave} stop at $r=J-1$, with the last group open
on the integers and one periodic weight left. In either
case the shifts are
\[
  a_l=\gamma_l(h_l-h_l')\bmod p,\qquad
             \gamma_l=d_{ij}/b_i
\]
at the step removing $d_{ij}$. In particular the multipliers
are units.

\subsect{The cost of an equality}
At step $l$ discard $h_l=h'_l$ before any Fourier expansion,
using the boundedness of the remaining average. If $T_l$
denotes the absolute value after step $l$, then
\[
 T_{l-1}\ll L_l^{-1/2}
    +\left(\E_{h_l,h'_l}\ind_{h_l\ne h'_l}T_l\right)^{1/2}
\]
up to negligible errors. At the end of a group we use the
return just proved. Supremums over the lists in an open
group can be moved inside the averages because the shifts
and their ranges are independent of these lists.
Substituting successively, using subadditivity of the root
and Jensen's inequality, bounds the initial absolute value by
a constant times
\begin{equation}\label{eq:finalmean}
    \sum_{l=1}^r L_l^{-1/2^l}+
    \left(\E\,\ind_{\forall l,\ h_l\ne h_l'}T_r\right)^{1/2^r}
\end{equation}
up to negligible errors. This is why the order of the
periods matters.

\subsect{The complete sum}
Write $W_r=D_{a_r}\cdots D_{a_1}W$.
Uniformly in $z\bmod p$ we have
\begin{equation}\label{eq:poles}
 \ab{\E_w W_r(w)e_p(zw)}
  \ll x^{o(1)}\sqrt{\frac{p_*(c,p)}p}\,
                      \prod_{l=1}^r (h_l-h_l',p)^{1/2}.
\end{equation}
To see this take a prime $\pi\parallel p$, $\pi>J$, with
$\pi\nmid c\prod_l(h_l-h_l')$. The signed multiplicities of
the subset sums of the shifts modulo $\pi$ are the coefficients
of
\[
                  \prod_{l=1}^r (X^{a_l}-1)
                     \pmod{X^\pi-1}
\]
over $\mathbb F_\pi$, using representatives $1,\ldots,\pi-1$.
The product before reduction vanishes at $1$ to order
exactly $r<\pi$ and $X^\pi-1=(X-1)^\pi$. Some coefficient
survives. Hence the phase modulo $\pi$ has a simple pole, even
after adding the linear term and multiplying by the unit from
the Chinese remainder theorem. A rational function of the form
$g^\pi-g+\mathrm{constant}$ cannot have such a pole. The Weil
bound \cite[Lemma~4.2]{Polymath} gives $O_J(\pi^{-1/2})$ for
the local average, with at most $2^r$ points excluded. Use one
at the other primes and prime powers. Multiplication proves
\eqref{eq:poles} since the product of the primes $\pi\le J$
is bounded, and $O_J(1)$ per distinct prime costs $x^{o(1)}$.

\subsect{The last average}
For $r=J$, $T_r=|\E_w W_r(w)|$ and we may use
\eqref{eq:poles} with $z=0$. For $r=J-1$ we have to bound
\[
   \ab{\frac1N\sum_n\Psi_1(n/N)V(n)W_r(n/b_m-c_1)},
                     \qquad d=d_J
\]
where $V$ has period $d$. Write $V(n)=\sum_{j\bmod d}b(j)e(jn/d)$.
By Parseval $\sum_j|b(j)|^2\le1$. Expand the last factor
modulo $p$. Each Fourier coefficient satisfies \eqref{eq:poles}
since $b_m$ is a unit. By Poisson summation with the smooth
weight the extra cost multiplying the right side is at most
a constant times
\[
  \sum_{j\bmod d}|b(j)|L(j),\qquad
        L(j)=\sum_{v\in\ZZ}(1+N|j/d+v/p|)^{-2}.
\]
Uniformly $L(j)\ll1+p/N\ll1$. Also $\sum_j L(j)\ll1+dp/N$
since $jp+vd$ runs through all integers exactly once, by
$(d,p)=1$. Cauchy--Schwarz gives a loss $O((1+dp/N)^{1/2})$.

Finally each pair of shifts gives
\[
 \E_{h,h'}\ind_{h\ne h'}(h-h',p)^{1/2}
  \le \sum_{\substack{d'\mid p\\d'\le L_l}}\sqrt {d'}\,
              \PP(h\ne h',\,d'\mid h-h')\ll\tau(p).
\]
Multiply for the independent pairs, then use \eqref{eq:finalmean}.
This proves both conclusions.
\end{proof}

\section{Sums over conductors}\label{sec:conductors}

We use the projection in two ways. The first is to allow a
small power loss where the estimates are uniform in the
residue. The second keeps the projection intact until
orthogonality has removed the small conductors.

\subsect{Two identities for the projection}
For units $b\bmod\ell$ put $z_{\ell,a}(b)=U_L(b;\ell,a)$.
We have
\begin{align}
  U_L(n;\ell,a)&=\sum_{b\bmod\ell}^{*}
                  z_{\ell,a}(b)\ind_{n\equiv b\bmod\ell},\qquad
       \sum_{b\bmod\ell}^{*}|z_{\ell,a}(b)|\le 1+L\tau(\ell),
                                                  \label{eq:mass}\\
     \sum_{b\bmod\ell}^{*} z_{\ell,a}(b)\chi(b)
         &=\ind_{f(\chi)>L}\chi(a)                   \label{eq:filter}
\end{align}
for any character $\chi\bmod\ell$. Stars on residue sums
require units. Each conductor dividing $\ell$ and at most
$L$ contributes at most $L$ characters. This proves the
bound in \eqref{eq:mass}, and \eqref{eq:filter} follows
by orthogonality and $f(\overline\chi)=f(\chi)$.

\subsect{The multiplicative large sieve}
For any positive integer $b$ write
\[
            A_b(\chi)=\sum_{(n,b)=1}\alpha_n\chi(n),
       \qquad B_b(\chi)=\sum_{(m,b)=1}\beta_m\chi(m).
\]
Here and below we use the elementary divisor moment estimates
$\sum_{n\le Y}\tau(n)^a\ll_a Y(\log(2Y))^{O_a(1)}$ for
fixed $a\ge0$. For instance bound $\tau(n)^a$ by the ordered
divisor function of order $2^{\lceil a\rceil}$ using the prime
power factors, and sum over ordered tuples.
The following is the usual large sieve argument behind
\cite[Lemma~5.2]{Drap}. Uniformly in $b$, for $1\le T\le x$,
\begin{align}
 &\sum_{\ell\le x}\frac1{\ph(\ell)}
       \sum_{\substack{\chi\bmod\ell\\T<f(\chi)\le2T}}
          |A_b(\chi) B_b(\chi)|                         \notag\\
 &\hspace{20mm}\ll(\log x)^{O(1)} x\left(
       \frac1T+\frac1{\sqrt N}+\frac1{\sqrt M}
                            +\frac T{\sqrt x}\right).    \label{eq:ls}
\end{align}
Indeed take $\ell=dt$ with $t=f(\chi)$. For fixed $d$ impose
coprimality with $bd$ in both sums and use primitive characters
of conductor $t$. As $\ph(dt)\ge\ph(d)\ph(t)$, Cauchy--Schwarz
and the multiplicative large sieve \cite[Chapter~7]{IK} give
\[
     \ll \frac{(\log x)^{O(1)}}{T\ph(d)}
                   \sqrt{NM(T^2+N)(T^2+M)} .
\]
Sum using $\sum_{d\le x}1/\ph(d)\ll\log(2x)$, which follows
by expanding $d/\ph(d)=\sum_{j\mid d}\mu(j)^2/\ph(j)$.

With both sums taken equal to $A_b$, the same argument gives
\begin{equation}\label{eq:lszero}
 \sum_{p\asymp P}\frac1{\ph(p)}
       \sum_{\substack{\chi\bmod p\\f(\chi)>L}}
           |A_b(\chi)|^2
       \ll (\log x)^{O(1)} N(P+N/L)
                \qquad(1\le L,\ P\ll x^{0.9}).
\end{equation}
In fact the dyadic bound is $N(T+N/T)$ up to logarithms.
In particular, we have no dependence on $\tau(b)$ in
\eqref{eq:lszero}.

\subsect{Restoring the expected count}
Suppose $N,M\ge x^\eps$ with $\eps>0$ fixed. Given a power
saving for the sum of $\cE_{x^\kappa}$ over a set of moduli
$\ell\le x$ with $0<\kappa<1/2$, we can pass to a logarithmic
saving of every order for $\cE_1$ on that set under
\eqref{eq:sw} on either sequence. In fact, for
$(\log x)^{D_0}<f(\chi)\le x^\kappa$, take $D_0$ sufficiently
large and use \eqref{eq:ls} with $b=1$. For
$1<t=f(\chi)\le(\log x)^{D_0}$ write $\ell=dt$ as above.
If $\alpha$ satisfies \eqref{eq:sw}, sum the discrepancy for
$\alpha\ind_{(\cdot,d)=1}$ against the primitive character
modulo $t$. Its mean is zero, giving
\[
          |A_1(\chi)|\ll_{D_1}
               t\,\tau(dt)^{B_1}N(\log x)^{-D_1}.
\]
Bound the other sum trivially. Summing with weight $1/\ph(dt)$
costs a power of $\log x$ depending on $D_0$ and the coefficient
bounds, by $d/\ph(d)\le\tau(d)$ and the divisor moments.
Choose $D_1$ last. This works equally for $\beta$.

In Proposition~\ref{prop:short}, one can first do this without
multiplicities since the summands in \eqref{eq:short} are
nonnegative. To reinstate them, they are at most $\tau(\ell)^s$,
and by \cite[Lemma~10.9]{May} with shift zero
\begin{equation}\label{eq:shiu}
   \cE_1(\alpha*\beta;\ell)\ll
       (x/\ell)(\tau(\ell)\log x)^{O(1)}\qquad(\ell\ll x^{0.51}).
\end{equation}
Here $|\alpha*\beta|$ on $[x,4x]$ is bounded by a fixed
power of $\tau$ times a power of $\log x$. The same bound on
each reduced class applies to their mean. Cauchy--Schwarz
between the unweighted sum and the sum weighted by
$\tau(\ell)^{2s}$ now suffices. For sums with a power saving
we can use $\tau(\ell)^s\le x^{o(1)}$ directly.

\section{Dispersion and the zero frequency}\label{sec:dispersion}

We prove \eqref{eq:short} in this and the next two sections.
We follow Maynard \cite[\S11]{May} through the first use of
Poisson summation. See also \cite[\S\S4--6]{Div} for the use
of divisors in this argument. Here $R$ can exceed $Q$. We
give the reduction with the projection retained and allow
the prime factors of $r_1\cdots r_s$ to be divided among
any fixed number of groups.

\subsect{Moving repeated primes}
We have $1\gap Q$ and $Z^2K\gap R$ in both
\eqref{eq:one} and \eqref{eq:several}. Consequently
\[
            N=QK\gap QR/Z^2\le\sqrt x.
\]
Write $\ell=qr$, $r=r_1\cdots r_s$, and $L=x^\kappa$.
Choose a small $\zeta>0$ depending on the margins, with
$\kappa<\zeta/4$. We discard $\ell_*>x^\zeta$. Up to any
$Y\ge1$ there are $O(Y x^{-\zeta/2})$ such integers, by
summing reciprocals over powerful numbers greater than
$x^\zeta$. Indeed powerful numbers have the form $i^2 j^3$,
so there are $O(\sqrt V)$ of them up to $V$. Each class costs
$O(x^{o(1)}x/\ell)$ by the pointwise divisor bound.
By \eqref{eq:mass} the total loss, including multiplicities,
is $O(x^{1+\kappa-\zeta/2+o(1)})$.

Count each remaining modulus once, up to a factor $x^{o(1)}$.
Fix one factorization and move from $r$ to $q$ all powers
of primes dividing $\ell_*$. Thus $r$ is squarefree and
$(q,r)=1$. Subdivide into dyadic ranges again. We retain
the same notation for the new lengths, ordering the $R_i$
afresh if necessary. The product $QR$ changes by at most
constant factors. All exponents change by $O_s(\zeta)+o(1)$.
Take $\zeta$ small enough to preserve the strict inequalities,
also with $Q^{-1/2}$ in \eqref{eq:one} multiplied by
$x^{\zeta/2}$ and with the left sides of the last two tests of
\eqref{eq:several} multiplied by $x^\zeta$. Any choice of a representation
by the new factors suffices for each $q,r$. There are only
$(\log x)^{O_s(1)}$ collections of dyadic ranges.

\subsect{The first square}
For each pair choose a reduced class $a_{q,r}\bmod qr$ and
a coefficient $c_{q,r}$ of modulus at most one, zero on
excluded pairs. For brevity write $z_{q,r}=z_{qr,a_{q,r}}$.
After choosing phases to take absolute values, apply
Cauchy--Schwarz in $q,m$ with $\beta_m$ outside the square.
This costs $O(QM(\log x)^{O(1)})$ in the square. Take a fixed
nonnegative smooth majorant $\psi$ of $\ind_{[1,2]}$, supported
in $[1/2,3]$. It suffices to show
\begin{equation}\label{eq:firstsquare}
 \sum_{q,m}\psi(m/M)
   \ab{\sum_{r,n} c_{q,r}\alpha_n
        \sum_{b\bmod qr}^{*} z_{q,r}(b)\ind_{mn\equiv b\bmod qr}}^2
                                    \gap MN^2/Q.
\end{equation}
Use $r',r''$ for the two copies of $r$, writing
\[
 r_0=(r',r'')\asymp R_0,\qquad
 r'=r_0s_1,\quad r''=r_0s_2,\qquad
 p=qr_0\asymp P=QR_0,\quad U=R/R_0.
\]
Then $s_i\asymp U$, $(s_1,s_2)=(p,s_1s_2)=1$.
For given unit classes $b,b'$ modulo $ps_1,ps_2$,
the two congruences are soluble in $m$ precisely when
\begin{equation}\label{eq:compatible}
   n_1/b\equiv n_2/b'\equiv w\bmod p,\qquad
        (w,p)=(n_1,s_1)=(n_2,s_2)=1.
\end{equation}
They specify one class of $m\bmod p s_1s_2$.

\subsect{Large common divisors}
Let $\lambda>0$ be small enough in terms of the margins,
and consider $R_0\ge Kx^{-\lambda}$. With fixed classes we
use the lattice count of \cite[Lemma~11.1]{May}.
The congruence between $n_1,n_2$ defines a lattice of
determinant $p$. If the admissible pairs include two
independent vectors, there are $O(N^2/P)$ pairs. Indeed the
sublattice they generate has covering radius $O(N)$ by
rounding in their basis. Disjoint Voronoi cells of the full
lattice about the pairs thus fit in a disc of radius $O(N)$.
Counting $m$, the total for this case is bounded by
\[
           x^{o(1)}P U^2\frac{N^2}{P}\left(1+\frac M{P U^2}\right).
\]
Otherwise write the pairs as $j(v_1,v_2)$ in one primitive
positive integer direction, ignoring empty sets. Each $v_i$
is invertible at the corresponding modulus. Hence $jm\ll NM$
is in one class modulo $ps_1s_2$. Count its factorizations
by $x^{o(1)}$ for a total of $O(x^{o(1)}(NM+PU^2))$.
Restoring both class weights by \eqref{eq:mass}, dividing
by $MN^2/Q$, and combining the cases gives
\[
   \ll x^{2\kappa+o(1)}
       \left(\frac{ZK}{R_0^2}+\frac1{R_0}+\frac1K+\frac Z{R_0N}\right)
   \gap 1.
\]
Here we used $Z\gap K$ and chose $\lambda$ and then $\kappa$
small enough. We can now assume $P<Nx^{-\lambda}$.

\subsect{Poisson summation}
Use $\widehat\psi(\xi)=\int\psi(y)e(-y\xi)\dd y$.
The zero frequency on \eqref{eq:compatible} has prefactor
$M\widehat\psi(0)/(p s_1s_2)$. Expand the compatibility
condition in characters modulo $p$. Lifting a character to
$ps_i$ preserves its conductor. Summing over $b,b'$ with
their original weights by \eqref{eq:filter} therefore gives,
before the prefactor and $c_{q,r'}\overline{c_{q,r''}}$,
\begin{equation}\label{eq:zero}
     \frac1{\ph(p)}\sum_{\substack{\chi\bmod p\\f(\chi)>L}}
       \overline{\chi(a_{q,r'})}\chi(a_{q,r''})
                      A_{s_1}(\chi)\overline{A_{s_2}(\chi)} .
\end{equation}
For fixed $s_1,s_2$ sum over $q,r_0$ by Cauchy--Schwarz and
\eqref{eq:lszero}, observing that each $p$ has at most
$x^{o(1)}$ representations. The prefactor is $O(M/(P U^2))$.
Summing over $s_1,s_2$ and dividing by $MN^2/Q$, we obtain
\[
               \ll \frac{x^{o(1)}}{R_0}\left(P/N+1/L\right)\gap1.
\]
There is no $x^{2\kappa}$ loss here.

\subsect{Single classes at the other frequencies}
The nonzero frequencies give a sesquilinear form in the two
lists of class weights. Divide each list by a common bound
$x^{\kappa+o(1)}$ from \eqref{eq:mass}. For each pair $q,r$
choose one class with probabilities equal to the moduli of
the normalized coefficients, retaining its phase. Complete
the probability to one by the zero vector. Take independent
choices for the two lists. The expectation recovers the form
with normalized coefficients. It suffices to prove a power
saving independent of $\kappa$ for any two lists with just
one class per pair and coefficients of modulus at most one.
We can then take $\kappa$ smaller and pay $x^{2\kappa+o(1)}$.

Set $k=N/P=K/R_0$. The Poisson frequencies $h_0\ne0$ may be
restricted to $|h_0|\ll x^{o(1)} P U^2/M\le x^{o(1)}Zk$.
Throughout the proof we can take a truncation factor $x^\omega$
for every fixed $\omega>0$, with error $O_A(x^{-A})$ by rapid
decay. Such bounds for all $\omega$ are written with $x^{o(1)}$.
Put
\[
 d_i=(h_0,s_i),\qquad s_1=d_1 t,\qquad s_2=d_2 u,\qquad
                         h_0=d_1d_2 h .
\]
Interchanging the two sides if necessary, take $d_1\le d_2$.
For the remainder of this proof $A,B$ denote lengths, with
\begin{equation}\label{eq:sizes}
 t\asymp A=\frac U{d_1},\qquad u\asymp B=\frac U{d_2},\qquad
 1\ll |h|\asymp H\ll x^{o(1)}\frac{Zk}{d_1d_2}.
\end{equation}
Each range of $h$ has one sign. In a nonempty sum $A,B\gg1$.
By squarefreeness, $(tu,pd_1d_2)=(t,u)=(h,tu)=1$.

At fixed $q,r_0,d_1,d_2$ separate
$\widehat\psi(Mh/(ptu))$ by partial summation on the three
intervals. Each mixed derivative in the scaled variables is
bounded by rapid decay. One can truncate by a common bound on
$|h_0|$ in the dyadic ranges above. After taking out a factor
$O(M/(P U^2))$, the rest of the prefactor also separates.
The subintervals may depend on $q,r_0$.

\subsect{The sum to estimate}
Let $b_t,b'_u$ be the two specified residues modulo $p$, and
let $a_t,a'_u$ be the two specified residues divided by $p$
modulo $t,u$ respectively. By the Chinese remainder theorem the
frequency $h_0$ cancels $d_1d_2$ in the additive character.
On \eqref{eq:compatible} we have $m\equiv1/w\bmod p$.
The resulting sum, with coefficients rescaled to modulus at
most one at a cost $x^{o(1)}$, is
\begin{align}
 \cS_3={}&\sum_{t,u,h} c_t c'_u c''_h
 \usum_{w\bmod p} e_p\left(\frac{h}{tu w}\right)
 \sum_{\substack{n_1\sim N,\ n_1\equiv b_t w\bmod p\\(n_1,d_1t)=1}}
  \alpha'_{n_1} e_t\left(\frac{a_t h}{u n_1}\right)
 \notag\\
 &\hspace{35mm}\times
 \sum_{\substack{n_2\sim N,\ n_2\equiv b'_u w\bmod p\\(n_2,d_2u)=1}}
  \beta'_{n_2} e_u\left(\frac{a'_u h}{t n_2}\right).\label{eq:S3}
\end{align}
Here $\alpha',\beta'$ arise from $\alpha$ and its conjugate.
Only the coprimality conditions above link $t,u,h$. Other
restrictions can be imposed on the individual labels.

Use $\avq=P^{-1}\sum_{q,r_0}$ over the allowed pairs.
We need the bound
\begin{equation}\label{eq:t3}
               \avq|\cS_3|\gap Pk^2 R_0 A B.
\end{equation}
In fact $P k^2 R_0=N^2/Q$ and $\sum_{d_1,d_2}A B\ll U^2(\log x)^2$.
Multiplying by $P$ and by $O(M/(P U^2))$ and summing proves
the required saving over $MN^2/Q$.

\section{Two congruences before squaring}\label{sec:classes}

The period of the first inverse phase in \eqref{eq:S3} may
exceed $N$. To reduce it, we prescribe the value of $h/u$ at
part of $t$ before taking a square. We will do the same at
a smaller part of $u$ before the next square. The asymmetry
allows us to count the resulting congruences.

\subsect{Two divisors}
Each $t$ divides $r'=r_0 d_1 t$ with its chosen decomposition
into $s$ factors. As $r'$ is squarefree, intersecting those
factors with $t$ by taking gcds gives a decomposition of $t$.
For $s\ge2$ let $\ell_t$ be the product of the first $s-1$ factors
of this decomposition. Do the same for $u$ in $r''=r_0d_2u$,
but take for $f_u$ just the first factor. If $s=1$, set
$\ell_t=f_u=1$. Split both divisors into dyadic ranges before
any squaring in this section. We have
\begin{equation}\label{eq:IJ}
 \ell_t\asymp I,\quad f_u\asymp J,\qquad
 I\ll R/D,\qquad J\ll E,\qquad t/\ell_t\ll D.
\end{equation}
In the case $s=1$ we use $I=J=1$ throughout.

\subsect{Removing the weight at $\ell_t$}
For fixed $t,n_1$ the residue $w$ is determined. Group the
terms in \eqref{eq:S3} by $h/u\bmod \ell_t$ and use the Chinese
remainder theorem on the phase at $t$. Its factor at $\ell_t$
is now a common unit complex number on each group. Take this
outside and apply Cauchy--Schwarz in $t,n_1$ and the group
residue. The cost in the square is $O(NAI)$.
In the sum of squares we can now drop $(n_1,\ell_t d_1)=1$ by
positivity, keeping $(n_1,t/\ell_t)=1$. We can also replace the
cutoff on $n_1$ by a fixed nonnegative smooth majorant
$\chi_0(n_1/N)$ with compact support.

Write
\[
  F_l(w,z;b)=\sum_{\substack{n\equiv bw\bmod p\\(n,l)=1}}
          \chi_0(n/N)e_l(z/n),\qquad
  U_{u,c}(w)=\sum_{\substack{n\sim N,\ n\equiv b'_u w\bmod p\\
                                      (n,d_2u)=1}}
                              \beta'_n e_u(a'_u c/n).
\]
For $l=1$ use the constant phase one. Each sum has modulus
$O(k)$. With $v,j$ denoting the second copies of $u,h$ put
\[
   \Delta=hv-ju,\qquad \lambda_{u,h}=c'_u c''_h,\qquad
   F_t^*(w,\Delta)=F_{t/\ell_t}\left(w,\frac{a_t\Delta}{\ell_t uv};b_t\right).
\]
The product $uv$ in the definition of $F_t^*$ will remain
fixed during the next square. We have shown that
$|\cS_3|^2\ll NAI\cS_4$ where
\begin{equation}\label{eq:S4}
 \cS_4=\sum_{u,v}\usum_{w\bmod p}
 \sum_{\substack{t,h,j\\\ell_t\mid\Delta}}
  \lambda_{u,h}\overline{\lambda_{v,j}}\,
  F_t^*(w,\Delta)e_p\left(\frac{\Delta}{tuv w}\right)
  U_{u,h/t}(w)\overline{U_{v,j/t}(w)} .
\end{equation}
The two triples $(t,u,h),(t,v,j)$ have the restrictions in
\eqref{eq:S3}. In particular $(h,tu)=(j,tv)=1$ and
$(t,uv)=1$. As $N=Pk$, Cauchy--Schwarz in $\avq$ reduces
\eqref{eq:t3} to
\begin{equation}\label{eq:t4}
                 \avq|\cS_4|\gap P k^3 R_0^2 A B^2/I.
\end{equation}
When $\Delta=0$, the primitive fractions $h/u$ and $j/v$
coincide, so $u=v$ and $h=j$. Counting trivially with
the bounds $O(k)$, these terms, divided by the target, cost
\[
          \ll\frac{I H}{B R_0^2}\ll x^{o(1)}\frac{ZK}D\gap1.
\]
We remove them before proceeding.

\subsect{Small reduced denominators when $s=1$}
For one factor we need the weaker diagonal condition
$Z^2 K\gap R$. This requires an extra step here. We give
the argument from \cite[\S4]{Div} in our notation.
For $s\ge2$ skip directly to the second square.

In this paragraph $I=J=1$, $t\ll R\gap Q$ by \eqref{eq:one},
and we write $F=F_t(w,z;b_t)$, $D_1=(t,z)$, $T_1=t/D_1$.
Then
\begin{equation}\label{eq:ms}
   \max_w|F|\ll x^{o(1)}(\sqrt{T_1}+k/T_1),\qquad
   \E_w|F|^2\ll x^{o(1)}(k+k^2/T_1^2).
\end{equation}
Indeed, by Poisson summation on the classes modulo $pt$,
\[
 F=\frac N{pt}\sum_{\ell\in\ZZ}
  \widehat{\chi_0}\left(\frac{\ell N}{pt}\right)
   e_p(\ell b_t w/t)
      \usum_{y\bmod t} e_t(z/y+\ell y/p).
\]
The term at zero has modulus $O(k/T_1)$ by the Ramanujan sum
formula. Otherwise the complete inner sum is
$O(x^{o(1)}\sqrt{T_1}(\ell,D_1))$ by Weil on $T_1$ and the
Ramanujan sum on $D_1$, using squarefreeness of $t$.
For the Weil bound one may use \cite[Lemma~4.2]{Polymath}
at each prime. Frequencies $|\ell|\ll x^{o(1)}t/k$ suffice
and are distinct modulo $p$ since $R\gap Q$.
For $a=1,2$ use
$\sum_{0<|\ell|\le V}(\ell,D_1)^a\ll \tau(D_1) V D_1^{a-1}$,
by counting multiples. The triangle inequality and Parseval
give \eqref{eq:ms}.

Take $z=a_t\Delta/(uv)$ so that $D_1=(t,\Delta)$.
Remove the terms $T_1\le\sqrt k$ in \eqref{eq:S4} with
$\Delta\ne0$, in ranges $D_1\asymp D_0$. To do so note that
\begin{equation}\label{eq:ums}
 \sum_{w\bmod p}\sum_{c\bmod u}|U_{u,c}(w)|^2\ll P k(B+k).
\end{equation}
Orthogonality over $c$ leaves pairs with both integers equal
modulo $pu$, with a factor $u$.
For fixed $u$ and fixed unit $c=h/t\bmod u$ there are
$O(x^{o(1)} H^2 A/D_0)$ choices of $h,j,t,v$ in the sum.
If $D_0\le B$, choose $h,j$, then $t$ in one class modulo
$u$ in $O(A/B)$ ways since $A\ge B$. Then choose $D_1\mid t$
and $v$ in one class modulo $D_1$ since $(h,t)=1$.
If $D_0>B$, choose $h,T_1$ and the nonzero integer
$z_0=\Delta/D_1$, of absolute value $O(HB/D_0)$. We have
\[
          D_1\equiv h/(c T_1),\qquad v\equiv z_0/(c T_1)
                                                            \pmod u.
\]
There are $O(D_0/B)$ choices of $D_1,v$ together, and $j$
is determined. This proves the claimed count.

By \eqref{eq:ms} we have $|F|\ll x^{o(1)}kD_0/A$ here.
Use the mean of the squared moduli to bound the product
of the two $U$ factors. By symmetry, \eqref{eq:ums} and the
count just given, the cost divided by the target in
\eqref{eq:t4} is
\[
 \ll x^{o(1)}\frac{H^2}{k A R_0^2}(1+k/B)
                   \ll x^{o(1)} Z^2 K/R\gap1.
\]
In the second inequality use \eqref{eq:sizes} and $K/R\gap1$.
For $s=1$ we can henceforth keep $t/(t,\Delta)>\sqrt k$.

\subsect{Removing the weight at $f_u$}
In the remaining sum, expand the last two sums of
\eqref{eq:S4}, using $n_2,n_3$ for their integers. Group by
$h/t\bmod f_u$ and take the part of the phase at $f_u$
outside as before. Apply Cauchy--Schwarz in
$u,v,w,n_2,n_3$ and this residue, at a cost $O(J B^2 P k^2)$
in the square. For each fixed $w$ each integer has $O(k)$
choices. In the sum of squares drop the conditions involving
$d_2$ and the coprimality of $n_2$ to $f_u$. Retain
$(n_2,u/f_u)=(n_3,v)=1$ and take the smooth majorant for
both cutoffs. Denote the resulting sum of squares by $\cS_5$.
For \eqref{eq:t4} it suffices to show
\begin{equation}\label{eq:t5}
             \avq\cS_5\gap P k^4 R_0^4 A^2 B^2/(I^2 J).
\end{equation}

Write $t',h',j'$ for the new copy and set
\begin{align*}
 \Delta'&=h'v-j'u,\qquad P_2=ht'-h't,\qquad P_3=jt'-j't,\\
 C&=t'\Delta-t\Delta'=vP_2-uP_3 .
\end{align*}
In addition to the earlier restrictions, now on both copies,
we have
\begin{equation}\label{eq:three}
  \ell_t\mid\Delta,\quad \ell_{t'}\mid\Delta',\quad
     \Delta\Delta'\ne0,\qquad f_u\mid P_2 .
\end{equation}
For each tuple, expansion gives a coefficient of modulus at
most one times $pT$, with the average over all $w\bmod p$
given by
\begin{align}
 T={}&\E_w \ind_{(w,p)=1} e_p\left(\frac{C}{tt'uv w}\right)
          F_t^*(w,\Delta)\overline{F_{t'}^*(w,\Delta')}
       \notag\\
 &\hspace{9mm}\times
        F_{u/f_u}\left(w,\frac{a'_uP_2}{f_u tt'};b'_u\right)
        \overline{F_v\left(w,\frac{a'_vP_3}{tt'};b'_v\right)} .
                                                           \label{eq:T}
\end{align}
The residues $b_t,b_{t'},b'_u,b'_v$ need satisfy no relations.
The four periods are
\[
          t/\ell_t,\qquad t'/\ell_{t'},\qquad u/f_u,\qquad v.
\]
For $s\ge2$ they are products of $1,1,s-1,s$ pairwise
coprime factors within each period, each of size $O(D)$.
One of the factors of $v$ is $O(E)$, since $v$ has the same
decomposition available as $u$ before the second congruence.
By the Chinese remainder theorem the coprimality indicators
and phases split into periodic factors of these sizes.

Use $\E_*$ for summation over $q,r_0,t,t',u,v,h,h',j,j'$
with all these restrictions, divided by $P A^2 B^2 H^4$.
This is a nonnegative measure of bounded mass. In
\eqref{eq:t5} we have $p\asymp P$ and thus it remains to show
\begin{equation}\label{eq:target}
       \frac{I^2 J}{R_0^4}\left(\frac Hk\right)^4 \E_* |T|\gap1 .
\end{equation}

\section{Counting the congruences}\label{sec:counts}

There are two reasons for keeping track of the integer $C$.
The complete sum loses a square root of $(C,p)$ before
taking roots. When $C\ne0$, averaging over $p$ pays for this.
When $C=0$, a count of equal rational numbers replaces the
complete sum.

\subsect{Equal fractions when $s\ge2$}
Suppose $C=0$ and $s\ge2$.
Use $|T|\ll k^4$. If $hj'=jh'$, then $(h',j')$ is a scalar
multiple of $(h,j)$. As $\Delta\ne0$, the equation $C=0$
shows that the scalar is $t'/t$. Coprimality in $h/t,h'/t'$
gives $t=t'$, $h=h'$, $j=j'$. Given $u,v,h,j$, there are at
most $x^{o(1)}A/I$ possible $t$, since $\ell_t$ divides the
nonzero integer $\Delta$ and $t$ is a multiple of $\ell_t$.

Otherwise fix the four frequencies. We have
\[
           \frac uv=\frac{ht'-h't}{jt'-j't},
\]
an injective fractional linear function of $t/t'$. The
denominator cannot vanish as that would force both $P_2$
and $P_3$ to vanish. A reduced fraction of height $l$, the
larger of its numerator and denominator, has $O(A/l)$
representations by $t,t'\asymp A$. As there are $O(l)$
fractions of height $l$, the sum of squares of these
multiplicities is $O(A^2\log(2+ A))$. Use the same estimate
for $u,v$ and apply Cauchy--Schwarz by injectivity. There
are $O(x^{o(1)} A B)$ choices of the four labels.

Together the costs in \eqref{eq:target} are
\begin{align}
 &\ll \frac{x^{o(1)}}{R_0^4}
       \left(\frac{I J H^2}{A}+\frac{I^2 J H^4}{AB}\right)
   \ll x^{o(1)}\left(\frac{I J (ZK)^2}R+
                         \frac{I^2 J (ZK)^4}{R^2}\right)\gap1.
                                                         \label{eq:Czero}
\end{align}
Here we used \eqref{eq:IJ} and $(ZK)^2 E\gap D$.

\subsect{Equal fractions when $s=1$}
Suppose $C=0$ and $I=J=1$ in the case $s=1$. The last bound
would require $(ZK)^2\gap R$ in place of $Z^2 K\gap R$.
Now the restriction before the second square pays twice,
once in each of the first two factors in \eqref{eq:T}.
Their reduced denominators are equal since
$\Delta/t=\Delta'/t'$. Write
\[
 D_1=(t,\Delta),\qquad D'_1=(t',\Delta'),\qquad
             T_1=t/D_1=t'/D'_1>\sqrt k.
\]
By \eqref{eq:ms} and Cauchy--Schwarz in $w$, using $O(k)$
for each of the last two factors, $|T|\ll x^{o(1)}k^3$.

Use the count in \cite[\S5]{Div}. Take dyadic sizes
$D_1,D'_1\asymp D_0$ and $d=(u,v)\asymp V_0$, and put
$u=dU_1$, $v=dV_1$ with $U_1,V_1\asymp B_0=B/V_0$.
There is an integer $a$ with
\[
               hD'_1-h'D_1=U_1a,\qquad jD'_1-j'D_1=V_1a.
\]
If $a=0$, coprimality gives $h=h'$, $D_1=D'_1$, hence
$t=t',j=j'$, giving $O(A B^2H^2)$ tuples.
Otherwise choose $d,U_1,V_1,h,j$, then $D_1\mid hV_1-jU_1\ne0$
since $(D_1,d)=1$. There are $O(HD_0/B_0)$ choices of $a\ne0$.
As $(h,D_1)=1$, the first equation fixes $D'_1$ modulo $D_1$,
giving $O(1)$ choices. The pair $h',j'$ is then determined.
Choose $T_1$ last, in $O(A/D_0)$ ways. The count is at most
\[
        x^{o(1)} V_0 B_0^2 H^2 \frac{HD_0}{B_0}\frac{A}{D_0}
                                 =x^{o(1)} ABH^3 .
\]
The two contributions to \eqref{eq:target} together are
\[
 \ll \frac{x^{o(1)}}{R_0^4}\left(\frac{H^2}{k A}+
                                  \frac{H^3}{k AB}\right)
     \ll x^{o(1)}\left(\frac{Z^2 K}R+\frac{Z^3 K^2}{R^2}\right)\gap1.
\]

\subsect{The case $C\ne0$}
We claim that
\begin{equation}\label{eq:pay}
       I^2J\,\E_* \ind_{C\ne0}(C,p)\ll x^{o(1)}.
\end{equation}
First fix $u,v$ and the four frequencies. Choose $\ell_t,\ell_{t'}$
among divisors of $\Delta,\Delta'$ and $f_u$ among divisors
of $u$. This costs $x^{o(1)}$ by \eqref{eq:three}. Choose
$t$ divisible by $\ell_t$ in $O(A/I)$ ways. Then $t'$ must be
divisible by $\ell_{t'}$ and congruent to $h't/h\bmod f_u$.
We have $(h,f_u)=(\ell_{t'},f_u)=1$, so there are
$O(1+A/(IJ))$ choices. This is $O(A/(IJ))$ because
\[
   \frac{IJ}A\ll \frac{IJ R_0d_1}{R}
     \ll x^{o(1)}\frac{IJ ZK}{R}\gap1
\]
by \eqref{eq:sizes}, \eqref{eq:IJ} and the first size
inequality for the relevant case in Proposition~\ref{prop:short}.
This enumeration applies even if the original choices of
divisors depended on $q,r_0$. We can therefore sum over
all $p\asymp P$ last, with multiplicity at most $x^{o(1)}$.
For each fixed nonzero $C$ of polynomial size,
$\sum_{p\asymp P}(C,p)\ll P\tau(|C|)$ by counting multiples.
This proves \eqref{eq:pay}.

Use Lemma~\ref{lem:return}. The normalization costs
$(N/p)^4\ll k^4$ and $(tt'uv,p)=1$. Also $p_*\le x^\zeta$.
In the sum $\E_*$ give each tuple the extra weight
$I^2J\ind_{C\ne0}$. By \eqref{eq:pay}, both the total weight
and the weighted sum of $(C,p)$ are $O(x^{o(1)})$. We may
therefore apply H\"older to each root in the lemma. The factor
left after normalization in \eqref{eq:target} is at most
$x^{o(1)}(ZK)^4$.

For $s=1$ take four differences in \eqref{eq:return}. This
bounds the contribution by
\[
        x^{o(1)}(ZK)^4
             \left(R/N+x^{\zeta/2} Q^{-1/2}\right)^{1/16}\gap1
\]
by \eqref{eq:one}. For $s\ge2$, use \eqref{eq:leave} with
$2s+1$ periods. Keep the order $t,t',u,v$. For $u$ and then
$v$, take differences in order of decreasing index $s,\ldots,2$
of the original factors, leaving the first factor of $v$.
A period of size $O(R_i)$ from index $i\ge2$ last occurs at
step $2s+2-i$, in the group at $v$. The periods at $t,t'$
are $O(R_s)$ and occur earlier. The bound is thus
\[
 x^{o(1)}(ZK)^4
   \left\{\sum_{i=2}^s
        \left(\frac{R_i}N\right)^{1/2^{2s+2-i}}+
        \left[x^\zeta\left(\frac1Q+\frac E N\right)\right]^{1/2^{2s+1}}
   \right\}\gap1 .
\]
Indeed $4\cdot 2^{2s+2-i}=2^{2-i}L_s$ and
$4\cdot2^{2s+1}=2L_s$, so \eqref{eq:several} applies with
our choice of $\zeta$.
The saving is
independent of $\kappa$ at all nonzero frequencies. Choosing
$\kappa$ as in Section~\ref{sec:dispersion} proves
\eqref{eq:short}. Section~\ref{sec:conductors} gives the
last assertion of Proposition~\ref{prop:short}.

\section{Choosing the factors away from the centre}\label{sec:lengths}

We turn to Theorem~\ref{th:proj}. Take $N\le M$ by symmetry,
$\nu=\log_x N$ and $\eta=\min(h/100,10^{-9})$. For
$\ell<x^{1/2-\eta}$ expand the projected kernel into characters
of conductor $>x^\kappa$. Summing \eqref{eq:ls} immediately
gives a power saving. Let
\[
            x^{1/2-\eta}\le\ell\le x^{1/2+h},
       \qquad \delta=\log_x\ell-1/2.
\]
We first treat $\nu\le1/2-3.015h$. For $\ell\in\cD_s(x,h,w)$
take $T=Nx^{-2.01h}$ in \eqref{eq:dense}. For the resulting
divisor $q$, write $k_0=\log_x(N/q)$ and $r=\log_x(\ell/q)$.
We have
\[
  2.01h\le k_0\le 2.01h+w,\qquad
  r=1/2-\nu+\delta+k_0.
\]
We work with the actual divisors and then put them in dyadic
ranges, changing their exponents by $o(1)$. Write
$z=2\max(\delta,0)$, so $z+k_0\le g$. In both cases below
$Z\gap K$ because $z\le 2h<k_0$, and $1\le T\le\ell$ by
the bounds on $\nu$.

\subsect{One factor besides $q$}
Suppose $a_1\le\nu\le1/2-3.015h$, with $a_1$ as in
\eqref{eq:threshold}. Take the factor $\ell/q$ of exponent $r$.
We have
\begin{align*}
 r-2z-k_0&\ge\min(0.015h,3.015h-\eta)>0,\\
 \nu-r-64g&\ge0.35h+w>0,\\
 (\nu-k_0)/2-64g&\ge0.125-192.645h-48w>0 .
\end{align*}
For the last inequality use $w\le0.00247-4.01h$.
These strict margins give \eqref{eq:one}.

\subsect{At least two factors besides $q$}
Suppose $a_s\le\nu<a_1$. Take the least $j\ge2$ for which
$\nu\ge a_j$. Thus $\ell/q\in D_{j-1,x^{32w}}$.
Put $B'=B_j=4^{j+1}g$. First note that
\begin{equation}\label{eq:capacitypositive}
          \nu>2B'+2.06h+w.
\end{equation}
For $j=2$ this follows from $a_2\ge1/6+B'$,
$B'\le0.15808$ and $2.06h+w\le0.00247$.
For $j\ge3$, minimality gives $a_j<a_{j-1}$, hence
\[
  B'\big(jW_j-(j+1)W_{j-1}/4\big)<1/2+3h-63w<1/2 .
\]
The coefficient of $B'$ is at least
$2.5j-1\ge2.5(j+1)-W_j$ since $W_j\ge3.5$. Thus
$\nu>2.5B'$, giving \eqref{eq:capacitypositive}.

The ceilings for the exponents of the $j$ factors are
\[
                 u_i=\nu-2^{2-i}B'-0.05h,\qquad 1\le i\le j .
\]
They are positive by \eqref{eq:capacitypositive} and increasing.
We need room for $j-1$ choices of divisors, each of which can
fall short by $32w$. Since $\sum_{i=1}^j2^{2-i}=W_j$ and
$r\le1/2-\nu+3.01h+w$, we have
\begin{align*}
 \sum_{i=1}^j u_i-(j-1)32w-r
  &\ge(j+1)\nu-1/2-W_j B'-(32j-31)w-(3.01+0.05j)h\\
  &\ge(0.09+0.05j)h>0 .
\end{align*}

Choose factors in order $j,j-1,\ldots,2$. When the remaining
integer is at most $x^{u_i}$, take it as the next factor and
fill the remaining positions with ones. Otherwise the integer
is in $D_{i-1,x^{32w}}$. Extract a divisor of exponent between
$u_i-32w$ and $u_i$ with quotient in $D_{i-2,x^{32w}}$.
By the displayed inequality, what is left for position one
has exponent at most $u_1$.

After sorting, the $i$-th exponent is still at most $u_i$
since at least $i$ of the exponents are at most $u_i$. The
largest exceeds the smallest by at least
\[
              \min(r,u_j-32w-u_1)\ge\min(r,B'-32w)>2g .
\]
Indeed $r>0.168$ since $a_1\le0.33151$ by \eqref{eq:hw},
and $B'\ge64g$. This gives the first size condition in
\eqref{eq:several}. For the second,
$\log_x q=\nu-k_0>2B'$ by \eqref{eq:capacitypositive}.
The remaining conditions follow from the ceilings $u_i$.

Use Proposition~\ref{prop:short} for each dyadic box. The
number of boxes is at most a fixed power of $\log x$ and the
margins depend only on $s,h,w$. This proves \eqref{eq:proj} in
the asserted range of $\nu$. The choices of factorizations
were allowed to change with $\nu$ for one and the same set
of moduli.

\section{Comparable lengths}\label{sec:centre}

Suppose now $1/2-3.015h<\nu\le1/2$. When $\nu=1/2$, the choices
above would give $r=\delta+k_0$ and could not satisfy
$r>2z+k_0$. We use an estimate that keeps a small factor of
the modulus in a sum over primitive characters. We record the
input explicitly, then explain its interaction with the
projection.

\subsect{The input}
For any reduced class and its projections put
\[
  I_d=\ind_{nm\equiv a\bmod d},\qquad
  J_d=\ind_{(nm,d)=1}/\ph(d),\qquad
  C_r=\prod_{\pi\mid r}(I_\pi-J_\pi)
\]
for primes $\pi$, with $C_1=1$. Let $\sigma=0.0100$.
We use \cite[Proposition~2.2, row $s=10$]{Div} in the
following form. Suppose
\begin{align}
  R^{20.9}\le q\le R^{25},\qquad 0\le u_0\le\sigma,&
                  \qquad R\ge 2,                       \notag\\
 R^{1-4.1\sigma}\le N/q\le R^{1+0.005\sigma},\qquad&
 R^{1-4.1\sigma}\le M/q\le R^{1+3.06\sigma-u_0}.    \label{eq:divhyp}
\end{align}
For squarefree $r\sim R$ coprime to a fixed $q$ choose reduced
classes independently modulo $q$ and $r$, allowing both to
vary with $r$. Then for $|\alpha_n|,|\beta_m|,|c_r|\le1$,
\begin{equation}\label{eq:div}
  \ab{\sum_r c_r \sum_{n\sim N,m\sim M}\alpha_n\beta_m I_q C_r}
                         \ll\sqrt{x} R^{1-u_0-0.005\sigma}.
\end{equation}
This is the only estimate from that preprint needed in our
proof.

\subsect{Expansion at a squarefree divisor}
In the modulus range of Section~\ref{sec:lengths} discard
$\ell_*>x^\eta$ by \eqref{eq:mass} at a cost
$O(x^{1-\eta/2+\kappa+o(1)})$ as in
Section~\ref{sec:dispersion}. Take $\kappa<\eta/4$.
By dense divisibility choose a divisor of $\ell$ of exponent
between $0.0228-w$ and $0.0228$. Remove its prime factors
dividing $\ell_*$. The remaining $t$ is squarefree,
$\ell=qt$, $(q,t)=1$, and
\[
                  0.0228-w-\eta\le\log_x t\le0.0228.
\]
Here $g$ will denote a divisor of $t$. At the chosen class
modulo $\ell$ expand
\begin{equation}\label{eq:expand}
                   I_\ell=\sum_{rg=t} J_g I_q C_r .
\end{equation}
Project in the class variable onto characters modulo $\ell$
with conductor $>x^\kappa$. On the left this gives
$U_{x^\kappa}(nm;\ell,a)$.

\subsect{When $qr$ is large}
If $qr\ge x^{1/2-\eta}$, then $g\le x^{h+\eta}$ and
$\log_x r\ge0.0228-w-h-2\eta$. In particular $r>x^\kappa$.
Every character in $I_q C_r$ has conductor divisible by
$r$, since the principal character was removed at each prime
of $r$. These terms of \eqref{eq:expand} survive unchanged.

In dyadic ranges $q\sim Q,r\sim R$ put
$\beta_0=\log_x R$, $\delta'=\log_x(QR)-1/2$, and
$u_0=\max(0,\delta'/\beta_0)$. Up to $o(1)$ we have
$0.0228-w-h-2\eta\le\beta_0\le0.0228$ and $-\eta\le\delta'\le h$.
By \eqref{eq:hw} we get $\beta_0>0.02032$ and
$\beta_0>100h+0.000049$ for large $x$. In particular
$21.9\cdot0.0228<1/2-\eta$ and
$26\cdot0.02032>1/2+h$ give the bounds on $q$ in
\eqref{eq:divhyp}. Also $h/\beta_0<\sigma$.
The exponents in base $R$ of $N/q,M/q$ are, up to $o(1)$,
\[
       1+\frac{\nu-1/2-\delta'}{\beta_0},
       \qquad 1+\frac{1/2-\nu-\delta'}{\beta_0}.
\]
The remaining conditions in \eqref{eq:divhyp} hold since
\[
     \frac{4.015h}{\beta_0}<4.1\sigma,\qquad
     \frac{\eta}{\beta_0}<0.005\sigma,\qquad
     \frac{3.015h+\eta}{\beta_0}<3.06\sigma .
\]

Fix $q,g$ and impose $(nm,g)=1$ in the two coefficients.
Each $r$ determines the original modulus. Its class and a
phase to remove the absolute value are allowed in
\eqref{eq:div}. Summing in $q,g$ with weight $1/\ph(g)$ and
rescaling the coefficients gives a bound
\[
 x^{o(1)} Q\sqrt{x} R^{1-u_0-0.005\sigma}
         =x^{1+o(1)}x^{\delta'} R^{-u_0-0.005\sigma}\gap x .
\]

\subsect{When $qr$ is small}
For $qr<x^{1/2-\eta}$, expansion of $C_r$ gives, also for
$r=1$, the projected expression
\[
       \sum_{ij=r}\mu(i)J_i U_{x^\kappa}(nm;qj,a)
\]
in place of $I_q C_r$, since lifting preserves conductors.
For fixed $g,i$ the weight $J_g J_i$ imposes coprimality to
$gi$ and gives a factor $1/\ph(gi)$. Each modulus
$v=qj<x^{1/2-\eta}$ occurs with multiplicity at most
$\tau(v)$. Apply \eqref{eq:ls} with $b=gi$ to the conductors
above $x^\kappa$, absorb $\tau(v)$ into $x^{o(1)}$ and sum
using $\sum_{g,i\le x}1/\ph(gi)\ll(\log x)^2$.
This completes the proof of \eqref{eq:proj}. Restoring
the expected count as in Section~\ref{sec:conductors} proves
Theorem~\ref{th:proj} and hence Theorem~\ref{th:main}.

\section{Arithmetic functions and variable endpoints}\label{sec:functions}

The projection allows us to vary the endpoint with the
modulus. In separating a product cutoff we can twist the
two sequences freely without having to preserve
\eqref{eq:sw}. We give the resulting statements for the
M\"obius function $\mu$, the Liouville function $\lambda$
and the von Mangoldt function $\Lambda$.

\subsect{Uniformity of the modulus conditions}
For subsequent use, fix $s$ and a compact subset $\mathcal K$
of the region \eqref{eq:hw}, and put
\[
  \cU_s(x,\mathcal K)=\left(\bigcup_{(h,w)\in\mathcal K}\cD_s(x,h,w)\right)
                   \cup\big([1,x^{1/2-\eta}]\cap\NN\big) ,
\]
where $0<\eta\le\min(10^{-9},\inf_{\mathcal K} h/100)$ is fixed.
For convolutions, \eqref{eq:proj} and its logarithmic version
hold on this union if $N,M\ge x^\eps$ for a fixed $\eps>0$
and we keep only those pairs for which $N,M\ge x^{a_s(h,w)}$.
Indeed, one can assign a single pair to each modulus. In
Section~\ref{sec:lengths} the margins are uniform by the
explicit strict inequalities there. We sum only over the number
of factors and the dyadic boxes of actual sizes, independently
of these assignments. In Section~\ref{sec:centre} the choices
of $\sigma$ and the exponent $0.0228$ remain the same and
the inequalities again have uniform margins. The small moduli
are covered by \eqref{eq:ls}. We can take one saving throughout
a compact interval of sufficiently small positive projection
exponents. The same uniformity holds in the next corollary.

\begin{cor}\label{cor:arithmetic}
Take $\cD_X=\cU_1(X,\mathcal K)$,
$f\in\{\mu,\lambda,\Lambda\}$ and $1\le b\le X^2$ an integer.
For every sufficiently small fixed $\kappa>0$ there is some
$\xi>0$ such that
\begin{equation}\label{eq:maxf}
 \sum_{\ell\in\cD_X}\max_{(a,\ell)=1}\max_{1\le y\le X}
    \ab{\sum_{\substack{n\le y\\(n,b)=1}}f(n) U_{X^\kappa}(n;\ell,a)}
                          \ll X^{1-\xi}.
\end{equation}
For $U_1$ in place of $U_{X^\kappa}$ the bound is
$O_A(\tau(b)^C X(\log X)^{-A})$ for all $A>0$ and some
absolute $C$. The same logarithmic bound holds with
the inner expression replaced by
\[
    \sum_{\substack{n\le y,\ (n,b)=1\\n\equiv a\bmod\ell}} f(n)
                -\ind_{f=\Lambda}\frac{y}{\ph(\ell)} .
\]
\end{cor}

\begin{proof}
\subsect{Sharp cutoffs}
First use two factors of lengths $N,M\ge x^{0.332}$,
$NM=x$ with $X^{1-\eps_0}\le x\ll X$ and $\eps_0>0$
sufficiently small. We can use \eqref{eq:proj} uniformly
on $\cD_X$ with $X^\kappa$ in the projection. Indeed in base $x$ use $w'=w\log_x X$ for dense
divisibility and $h'=(1/2+h)/(1-\eps_0)-1/2$ for the
level. The proof with one factor uses only the strict
inequalities in the first case of Section~\ref{sec:lengths}
and the checks for \eqref{eq:divhyp} in
Section~\ref{sec:centre}. They all have positive slack at
$\eps_0=0$ and $x=X$, including at the boundary of
\eqref{eq:hw}, since $a_1\le0.33151<0.332$. They persist
in a neighbourhood, so we may use the proof even if
$h',w'$ are slightly outside \eqref{eq:hw}.
For the extra moduli $\ell\le X^{1/2-\eta}$ use
\eqref{eq:ls} directly, taking $\eps_0<\eta/2$.
The projection exponent
$\kappa\log_x X$ remains in a compact subinterval of the
permitted range.

We can impose $mn\le y_\ell$, with arbitrary $1\le y_\ell\le X$,
in the projected estimate. Use truncated Perron inversion
at $\lfloor y_\ell\rfloor+1/2$ with real part $1/\log X$ and
height $X^{10}$. The error is $O(X^{-9})$ per product, since
the logarithm of the ratio of the cutoff to $mn$ is bounded
away from zero by $\gg X^{-1}$ in absolute value. This follows
also by integrating the two tails by parts. The factor involving
$y_\ell$ is bounded, the measure in the integral has total
variation $O(\log X)$ and the two twisted sequences have the
same majorants. For each frequency the sequences are common
to all the moduli. This proves the assertion with the extra
cutoff.

\subsect{Reduction to products}
Let $\mathbf e$ be the identity for convolution and
$\mathbf1$ the constant function one. Put
$M_0=\mu\ind_{n\le X^{1/4}}$ and $B_0=\mathbf e-M_0*\mathbf1$.
As in the identities of Heath-Brown \cite{HBid}, the
geometric series terminates. Up to $X$ we have
\[
  \mu=M_0*(\mathbf e+B_0+B_0^{*2}+B_0^{*3}),\qquad
  \Lambda=\mu*\log,\qquad
  \lambda=\mu*\ind_{\mathrm{squares}} .
\]
Indeed $B_0$ vanishes for $n\le X^{1/4}$, so $B_0^{*4}$
vanishes for $n\le X$, and $M_0=\mu*(\mathbf e-B_0)$.

In the last identity discard squares $d^2$ with $d>X^{1/20}$.
The number of pairs in any reduced class $d^2 v\equiv a\bmod\ell$,
$d^2v\le X$, in this tail is
\[
          \ll X^{o(1)}\left(X^{19/20}/\ell+X^{1/3}\right).
\]
For $d\le X^{1/3}$ count $v$ in one class. For larger $d$,
sum over $v\le X^{1/3}$. The number of square roots of a unit
modulo $\ell$ is at most $4\cdot 2^{\omega(\ell)}$ by the local
unit groups, where $\omega$ counts distinct prime factors.
Summing the lengths $\sqrt{X/v}$ in these classes costs at
most $X^{2/3+o(1)}/\ell$ in addition to the errors of counting.
By \eqref{eq:mass} we can afford the tail after summing over
$\ell$.

Expand the remaining products into the individual variables
$M_0,\mathbf1,\log$ and the truncated square indicator, omitting
any convolution identities. Impose coprimality with $b$ on every variable and
split each into dyadic ranges. All grouped coefficients have divisor bounds up to
fixed powers of $\log X$. Products of sizes
$\ll X^{1-\eps_0}$ are negligible by counting in each class
and using \eqref{eq:mass}, taking $\kappa<\eps_0/3$.
We may include fixed constants in this cutoff.

If a variable has size $>X^{0.665}$, its weight is one or a
logarithm. For fixed product $v$ of the other variables,
$U_{X^\kappa}(vn;\ell,a)$ vanishes if $(v,\ell)>1$ and
otherwise has period $\ell$, mean zero and absolute sum
$O(X^{\kappa+o(1)})$ over one period by \eqref{eq:mass}.
Inclusion-exclusion of $(n,b)=1$ replaces $v$ by $vj$ and
the interval by its dilation by $1/j$ for $j\mid b$. We lose
at most $\tau(b)=X^{o(1)}$. Partial summation handles the
logarithm. Since $v\ll X^{0.335}$, the total over these
terms and the moduli is $O(X^{0.335+\kappa+1/2+h+o(1)})$,
where $h$ may be replaced by its upper bound.

Otherwise isolate one variable of size at least $X^{0.3325}$
if available. If all are shorter, multiply together sizes
until first reaching $X^{0.3325}$. The first group has size
between $X^{0.3325}$ and $X^{0.665}$ and the complementary group
has size $\gg X^{0.335-\eps_0}$. Split each group into a bounded
number of dyadic intervals. Both lengths exceed $x^{0.332}$,
and the argument for sharp cutoffs proves \eqref{eq:maxf}.

\subsect{The deleted conductors}
For $(\log X)^{D_0}<f(\chi)\le X^\kappa$, use \eqref{eq:ls}
on the two groups after the same Perron inversion and take
$D_0$ sufficiently large. In \eqref{eq:ls} one may use $X$
in place of $x$ as the limit for $\ell$, by the same proof.
For short products, long free variables and the tail of the
squares the direct arguments still apply. The difference
of projections has mean zero and the same bound up to a
constant in \eqref{eq:mass}.

For $1<t=f(\chi)\le(\log X)^{D_0}$ work with $f$ itself
against the primitive character modulo $t$, with an additional
coprimality condition to $d=b\ell/t$. For $\Lambda$ use
Siegel--Walfisz \cite[Chapter~5]{IK} and remove powers of
primes dividing $d$ at logarithmic cost. For $\mu$ the
classical bound of Davenport \cite{Dav} against additive
characters gives every logarithmic saving by Fourier expansion
modulo $t$. For $\lambda$ use $\mu*\ind_{\mathrm{squares}}$,
bounding squares larger than $X^{1/2}$ trivially at total
cost $O(X^{3/4})$.

For the last two functions, restriction to $(n,d)=1$ amounts
to convolution with coefficients of modulus at most one on
integers $u$ whose prime factors divide $d$. This follows by
inverting the local factors at those primes. On this support,
\[
       \sum_u 1/u\ll \tau(d)^{O(1)},\qquad
       \sum_{u>X^{1/2}}1/u\ll X^{-1/4}\tau(d)^{O(1)}
\]
by Euler products, using exponent $1/2$ in the second.
The logarithmic savings are uniform in $y$, by using the
trivial bound for sums whose lengths are too small. For
example, after the restriction $u\le X^{1/2}$, a bound
$O(X^{1/4})$ for each sum of length at most $X^{1/4}$ costs
at most $O(X^{3/4})$ altogether. For the longer sums the
unrestricted estimates above apply at their own length.
The summation over $\ell/t,t$ is as in
Section~\ref{sec:conductors}, using
$\tau(d)\le\tau(b)\tau(\ell/t)$. The exponent of $\tau(b)$
arises only from the two Euler products above and is independent
of the logarithmic saving. The same argument for $t=1$
controls the principal part for $\mu,\lambda$. For $\Lambda$
use the prime number theorem with the classical logarithmic
savings, at a further cost $O((\log X)^2)$ per sum before
division by $\ph(\ell)$ to remove powers of primes dividing
$b\ell$. This proves both versions of the logarithmic estimate.
\end{proof}

\section{Polynomial congruences with multiple roots}\label{sec:roots}

Consider, for example, the condition $(n-c)^2\equiv0\bmod p^{2a}$.
Its $p^a$ roots form a single class modulo $p^a$. This reduces
the modulus and may leave us with a divisor on which the original
density hypothesis fails. We will compare the change in density
with the reduction in size.

Fix a positive integer $D$. For each modulus $\ell$ take
integer polynomials $F$ of degree at most $D$ whose content is
coprime to $\ell$. All maxima over $F$ below are finite after
reduction modulo $\ell$. Write
\[
  H_F(n)=\ind_{\ell\mid F(n)},\quad
  H_{F,G}(n)=H_F(n)\ind_{(n,\ell)\le G},\quad
  \gamma_F(\ell)=\frac{1}{\ph(\ell)}\usum_{a\bmod\ell} H_F(a).
\]
To project on all residue classes, use the action of the units.
For a function $H$ modulo $\ell$ put
\[
 \Pi_{\ell,>L}H(n)=H(n)-\frac1{\ph(\ell)}
       \usum_{u\bmod\ell}H(un)
       \sum_{\substack{\chi\bmod\ell\\ f(\chi)\le L}}\overline{\chi(u)}.
\]
Thus for $L=1$ the subtracted average is taken over the
classes with the same gcd as $n$. On an indicator of a reduced
class $a$ the projection is $U_L(\cdot;\ell,a)$.

\begin{thm}\label{th:poly}
Fix $h,w$ as in \eqref{eq:hw}. For $\cD=\cD_1(X,h,w)$,
$f\in\{\mu,\lambda,\Lambda\}$ and $A>0$ we have
\begin{equation}\label{eq:poly}
 \sum_{\ell\in\cD}\max_F\max_{1\le y\le X}
 \ab{\sum_{n\le y}f(n)H_F(n)-\ind_{f=\Lambda} y\gamma_F(\ell)}
                              \ll_{D,A,h,w} X(\log X)^{-A}.
\end{equation}
For $H_F$ replaced by $\Pi_{\ell,>X^\kappa}H_F$, with no
main term, the bound is $O(X^{1-\xi})$ for each sufficiently
small fixed $\kappa>0$ and some $\xi>0$.

For the convolutions of Theorem~\ref{th:proj} write $X=NM$,
$N\le M$, $a_s=a_s(h,w)$ and suppose $N\ge X^{a_s}$. If one
sequence satisfies \eqref{eq:sw}, then for every $A>0$,
\begin{equation}\label{eq:polyunits}
 \sum_{\ell\in\cD_s(X,h,w)}\max_F
 \ab{\sum_n(\alpha*\beta)(n)\big(H_{F,1}(n)
                 -\ind_{(n,\ell)=1}\gamma_F(\ell)\big)}
                                  \ll X(\log X)^{-A}.
\end{equation}
Without \eqref{eq:sw}, for every sufficiently small fixed
$\kappa>0$ there exist $\xi,C>0$ such that for $1\le G\le N$,
\begin{align}
 &\sum_{\ell\in\cD_s(X,h,w)}\max_F
 \ab{\sum_n(\alpha*\beta)(n)\big(\Pi_{\ell,>X^\kappa}H_{F,G}\big)(n)}
                    \notag\\
 &\hspace{35mm}\ll X^{1-\xi}+X(\log X)^C\sqrt{G/N}.
                                                       \label{eq:Gbound}
\end{align}
The constants for convolutions can also depend on $D$,
in addition to the parameters of Theorem~\ref{th:proj}.
\end{thm}

For example, one can take $F(n)=n^2-b_\ell$ with any
$b_\ell$, or $F(n)=n(n-1)^2$. In the first example with
$b_\ell=-1$ and $f=\lambda$, \eqref{eq:poly} concerns
$\lambda(n)$ on the arguments satisfying the congruence.
It leaves open the contribution of the cofactor $(n^2+1)/\ell$
to the sign of $\lambda(n^2+1)$.

\begin{proof}
\subsect{Classes over prime powers}
We follow the induction of Cochrane, Granville and Zheng
\cite[Proposition~2 and its proof]{CGZ}, who also discuss
earlier work of Stewart. We keep the whole classes during the
induction, including at the small powers. If the reduction of
$F$ modulo a prime $p$ is nonzero of degree $k$, the solutions
of $p^a\mid F(n)$, $a\ge1$, are a disjoint union of at most
$k$ classes, each modulo some $p^j$ with
\[
                  1\le j\le a\le k j.
\]
For $k=0$ there are none. For each root $c$ of multiplicity
$m$ modulo $p$, expand $F(c+T)=\sum_i c_i T^i$ over the
integers. Put $v=\min_i(i+v_p(c_i))$ with $v_p(0)=\infty$.
Then $1\le v\le m\le k$. If $a\le v$, take the whole class
$c\bmod p$. Otherwise $p^{-v}F(c+pT)$ is integral with
nonzero reduction of degree at most $v$. Induct on $a$, at
level $a-v$. We get at most $v$ classes with exponents $j'$
and $a-v\le vj'$. Each gives a class at $j=j'+1\le a$ and
$a\le k j$. The sum of the multiplicities is at most $k$.

Combining by the Chinese remainder theorem writes $H_F$ as
the sum of indicators of at most $D^{\omega(\ell)}$ disjoint
classes $c\bmod r$, with
\begin{equation}\label{eq:rpow}
                    r\mid\ell,\qquad \ell\mid r^D.
\end{equation}
In particular $r$ and $\ell$ have the same prime divisors.

\subsect{The gcd with the original modulus}
In one such class fix $d=(n,\ell)$ and put $n=dj$. Necessarily
$(d,r)=(c,r)=g$. For such $d$ put
\[
   q=r/g,\qquad a=(c/g)/(d/g)\bmod q,\qquad
   b=\prod_{\substack{p\mid\ell/d\\p\nmid q}}p .
\]
Then $(d/g,q)=1$, $b\mid d$, $dq\mid\ell$ and $\ell\mid(dq)^D$.
The test on $n$ becomes
\[
             d\mid n,\qquad (j,b)=1,\qquad j\equiv a\bmod q.
\]
Applying $\Pi_{\ell,>L}$ gives exactly
\begin{equation}\label{eq:orbit}
       \ind_{d\mid n}\ind_{(j,b)=1} U_L(j;q,a),
\end{equation}
interpreted as zero unless $d\mid n$. Indeed the first two
conditions are invariant on the orbit. Reduction of units from
$\ell$ to $q$ is surjective, and averaging over its kernel
annihilates all characters except those lifted from $q$.
Lifting preserves conductors. This also covers $q=1$.

Choose a maximizing $F$ and, where needed, $y$ for each
$\ell$ before decomposing. For fixed $d,q$ there are at most
$\tau(dq)^{O_D(1)}$ terms from all $\ell$, since
$\ell\mid(dq)^D$ and $\tau((dq)^D)\le\tau(dq)^D$.
We may sum separately over $b\mid d$. For $d=1$ we have
$q=r$ and each unit class retained in \eqref{eq:rpow} has
proportion $1/\ph(r)$ among the units of $\ell$. These
proportions sum to $\gamma_F(\ell)$.

\subsect{Loss of divisors and change of scale}
Put $Y=X^{1/2+h}$, $x=X/d$, $u=\log_X d$,
$t=\log_X(Y/q)\ge u$. In particular $x\ge X^{1/2-h}$.
Take $\eta=\min(10^{-9},h/1000)$. For $q<x^{1/2-\eta}$ we
will need no density condition. Otherwise
\[
  t\le h+u/2+\eta(1-u)\le h+t/2+\eta,\qquad t\le2.02h .
\]
Put
\[
          h'=\frac{h-0.4t}{1-u},\qquad w'=\frac{w+t}{1-u}.
\]
We claim that $q\in\cD_s(x,h',w')$. First,
$q=X^{1/2+h-t}\le x^{1/2+h'}$ since $u/2\le0.6t$.
For density we use the argument of
\cite[Lemma~2.10(i)]{Polymath} with one-sided choices.
For $l\in D_{j,z}$ and $v\mid l$, we have
$l/v\in D_{j,vz}$. Indeed for $T\le l/v$ with $T\ge1$,
replace the divisor $e\in[T/z,T]$ of $l$ by $e/(e,v)$.
This divides $l/v$, lies in $[T/(vz),T]$ and leaves
the quotient $(l/e)/(v/(e,v))$. Induction from $j=0$
proves the assertion. Apply the same argument to
\eqref{eq:dense} with $v=\ell/q\le X^t$. It suffices to
increase the two widths to $X^{w+t}$ and $X^{32w+t}$.
These are at most $x^{w'}$ and $x^{32w'}$, respectively.

The new pairs lie in a compact subset of \eqref{eq:hw}.
Indeed $0.192h\le h'\le h$ and $w'\ge w$, while
\[
  w'+4.01h'=\frac{w+4.01h-0.604t}{1-u}\le w+4.01h,\qquad
  w'+101h'=\frac{w+101h-39.4t}{1-u}\le w+101h
\]
by $u\le t$ and \eqref{eq:hw}. Moreover,
\begin{equation}\label{eq:thresholdchange}
  (1-u)a_s(h',w')=a_s(h,w)-\frac{u}{2s+2}-b_s t
                                               \le a_s(h,w)-u .
\end{equation}
Here $b_1=19$ and for $s\ge2$,
\[
 b_s=\frac{0.604 W_s4^{s+1}-(32s-31)+1.2}{s+1}+0.04>1,
\]
as $W_s\ge3$ and $4^{s+1}\ge32s$. The exponent of $X^\kappa$
in base $x$ lies between $\kappa$ and $3\kappa$.

\subsect{Summing the arithmetic functions}
For $\lambda(dj)=\lambda(d)\lambda(j)$ use
Corollary~\ref{cor:arithmetic} with the restriction to
$(j,b)=1$ in \eqref{eq:orbit}. For
$\mu(dj)=\mu(d)\mu(j)\ind_{(j,d)=1}$ use $d$ in place of
$b$. The endpoint is $y/d$ and $d\le x^2$. If $y<d$ there
is no sum. For $\Lambda$ and $d>1$, only powers of a single
prime can contribute, at cost $O((\log X)^2)$ for each class
and $d$, also after projection since $|U_L|\le2$. Thus these
terms cost at most $Y X^{o(1)}$ in total, with no main term.
For $d=1$ the main terms combine as above.

For the projected bound the multiplicities cost $X^{o(1)}$
and a fixed power saving in $x$ saves a fixed power of $X$.
In \eqref{eq:poly} use Cauchy--Schwarz to restore any weight
$\tau(q)^{O_D(1)}$ as at \eqref{eq:shiu}. Here a pointwise
bound $O((x/q)(\tau(q)\log X)^{O(1)})$ follows just by
counting. Sum in $d$ using
$\sum_{d\le Y}\tau(d)^C/d\ll(\log X)^{O_C(1)}$ for fixed $C$.
The same reasoning with $d=1$ proves \eqref{eq:polyunits}
from Theorem~\ref{th:proj} and \eqref{eq:shiu}.

\subsect{The two lengths after division}
For \eqref{eq:Gbound} and $d\le G$ write the original variables
as $n_1,n_2$. On $d\mid n_1 n_2$ put
\[
    i=(n_1,d),\qquad n_1=i v,\qquad n_2=(d/i)w_0,\qquad
                      (v,d/i)=1 .
\]
This counts each pair once. For fixed $i\mid d$ and $b\mid d$
we are left with a convolution on $vw_0$ with lengths
$N/i,Mi/d$ and restrictions to $(v w_0,b)=1$ and $(v,d/i)=1$.
These are imposed on the two coefficients separately.
After a loss of $\tau(d)^{O(1)}$ the divisor bounds hold
in base $x$, since $x\ge\sqrt X$. The coefficients are
common to all $q$.

For $q\ge x^{1/2-\eta}$ both lengths are at least
$N/d\ge x^{a_s(h',w')}$ by \eqref{eq:thresholdchange}.
Apply \eqref{eq:proj} on the union of families as in
Section~\ref{sec:functions}. The sum over $d\le G$ costs
at most $X^{o(1)}$ times a harmonic sum after normalization by
$X$. This gives the first term of \eqref{eq:Gbound}.

\subsect{Weights in the large sieve range}
For $q<x^{1/2-\eta}$ denote the shorter remaining length by
$n_0$ and the other by $m_0=x/n_0$. Here $n_0$ might be as
small as one. In \eqref{eq:ls} we must allow a weight
$\tau(q)^{C_0}$ for some fixed $C_0$, keeping a logarithmic
loss on the term $1/\sqrt{n_0}$. Take conductors $t\sim T$,
$T\ge X^\kappa/2$ and $T\le x^{1/2-\eta}$, and write $q=lt$.
A weight $\tau(l)^{C_0}$ costs only logarithms after summation
with $1/\ph(l)$. If $T<n_0$, every term of \eqref{eq:ls}
saves a power and we can afford $\tau(t)^{C_0}=X^{o(1)}$.

If $T\ge n_0$, put all the conductor weight on the shorter
factor in Cauchy--Schwarz. With $A_l,B_l$ as in
Section~\ref{sec:conductors} for these two lengths and with
the coefficients normalized as above, we have
\begin{align*}
 \sum_{t\sim T}\frac{\tau(t)^{2C_0}}{\ph(t)}
       \sum_{\chi\bmod t}^{*}|A_l(\chi)|^2
       &\ll n_0 T(\log X)^{O(1)},\\
 \sum_{t\sim T}\frac1{\ph(t)}
       \sum_{\chi\bmod t}^{*}|B_l(\chi)|^2
       &\ll m_0(T+m_0/T)(\log X)^{O(1)} .
\end{align*}
Stars on character sums indicate primitive characters.
In the first sum enlarge to all characters. Only the diagonal
remains since the interval has length at most $t$. The second
bound is the multiplicative large sieve. We obtain
\[
           \ll x(\log X)^{O(1)}(T/\sqrt x+1/\sqrt{n_0}) .
\]
The term $T/\sqrt x$ saves a power and
$1/\sqrt{n_0}\le\sqrt{d/N}$. Summing over the dyadic ranges,
then $i,b$ and finally $d\le G$ with weight $\tau(d)^{O(1)}/d$
gives \eqref{eq:Gbound}.
\end{proof}

\subsect{Separating conductors}
One may even take the sum over conductors $t>L$ outside each
absolute value and maximum in the projected estimates, with
$L=X^\kappa$. For $t\mid\ell$ the projection $P_t$ onto exact
conductor $t$ is
\[
 P_t=\sum_{v\mid t}\mu(t/v)A_v ,
\]
where $A_v$ averages the translates by units congruent to
one modulo $v$. Indeed $\sum_{t\mid v}P_t=A_v$ by
orthogonality. Now $P_t=\Pi_{\ell,>L}P_t$ for $t>L$ and the
families of tests are stable under multiplication of the
argument by a unit. For a polynomial this just replaces
$F(T)$ by $F(uT)$, with the same condition on the content.
Thus the sum of maxima costs at most $\tau(\ell)^2$ times the
original maximum at each modulus. In \eqref{eq:Gbound} this
weight is at most $\tau(d)^{2D}\tau(q)^{2D}$ by
\eqref{eq:rpow}, so it is allowed in the last calculation.

\section{How large a gcd can we allow?}\label{sec:size}

The factor $\sqrt{G/N}$ in \eqref{eq:Gbound} is necessary up
to logarithms, even for linear polynomials and with
\eqref{eq:sw} on both sequences. We give a construction that
works on a single range of squarefree smooth moduli.

\begin{prop}\label{prop:lower}
Fix $0<\gamma_0<\nu\le1/2$, $h>0$ and
\[
       1/2<\theta<\min(1/2+h,1-\nu+\gamma_0,1).
\]
Put $X=NM$, $N=X^\nu$ and let $X^{\gamma_0}\le G\le N$.
For all sufficiently large $X$ there are real sequences
$\alpha,\beta$, bounded in modulus by one and satisfying
\eqref{eq:sw} with uniform constants, such that
\begin{align}
 &\sum_{\substack{X^\theta/2<\ell\le X^\theta\\
                 P^+(\ell)\le X^h,\ \mu^2(\ell)=1}}
 \max_{\substack{c\bmod\ell\\(c,\ell)\le G}}
 \ab{\sum_j(\alpha*\beta)(j)
         \big(\Pi_{\ell,>X^\kappa}\ind_{\cdot\equiv c\bmod\ell}\big)(j)}
                     \gg \frac{X}{(\log X)^{C_1}}\sqrt{G/N}
                                                    \label{eq:Glower}
\end{align}
for some fixed $C_1$ and all sufficiently small fixed
$\kappa>0$. We can take $\alpha_n=1$ for $n\sim N$.
\end{prop}

Consequently, for fixed $\nu\ge a_s$ in
Theorem~\ref{th:poly}, a power saving uniform over the allowed
sequences in \eqref{eq:Gbound} holds precisely when
$\liminf\log_X(N/G)>0$. A logarithmic saving of every order
holds precisely when $\log(N/G)/\log\log X\to\infty$.
Here $1\le G=G(X)\le N$ and $\kappa$ is fixed sufficiently
small. Indeed take $\gamma_0=\nu/2$ and apply the proposition
on a subsequence if either condition fails. A linear
polynomial $F(T)=T-c$ gives the class in \eqref{eq:Glower},
and all the moduli belong to $\cD_s(X,h,w)$. For
$G=NX^{-\delta}$ with fixed $\delta>0$ small enough in
terms of $\xi$ and $\nu$, the upper and lower bounds both
have exponent $1-\delta/2$.

\begin{proof}
\subsect{One test for many moduli}
Write $H=N/G$, $Q=X^\theta/G$ and $L_0=\log X$. Both $Q/H$
and $M/Q$ exceed fixed positive powers of $X$. Form sets
$\mathcal G,\mathcal Q$ of products of $k,l$ distinct primes
respectively from the intervals
\[
  ((3G/4)^{1/k},(4G/5)^{1/k}],\qquad
  ((9Q/10)^{1/l},Q^{1/l}].
\]
Take $k$ so that $\nu/k<h$ and then $l$ so that
$(\theta-\gamma_0)/l<\gamma_0/(2k)$. The intervals are
disjoint and their primes lie between $X^\sigma$ and $X^h$
for some fixed $\sigma>0$ and large $X$. Thus
\[
          \#\mathcal G\asymp G/L_0^k,\qquad
          \#\mathcal Q\asymp Q/L_0^l
\]
by the prime number theorem. Each $\ell=gq$ occurs once,
and for $\kappa<\sigma$ only the principal character is
removed. The class $g\bmod gq$ gives the weight
$\ind_{g\mid j} U_1(j/g;q,1)$ by \eqref{eq:orbit}.

For $m\sim M$ let
\[
 B_q(m)=\sum_{4H/3<t\le5H/2}\ind_{tm\equiv1\bmod q}.
\]
It takes values zero and one since $q$ exceeds $5H/2$.
If it equals one then for every $g\in\mathcal G$ we can
use $n=gt\sim N$ to reach the desired class. We have
\begin{equation}\label{eq:Bbounds}
       \sum_{m\sim M}B_q(m)\asymp MH/Q,\qquad
       \sum_{q\in\mathcal Q}B_q(m)\ll H .
\end{equation}
For the first bound there are $\asymp H$ possible $t$
coprime to $q$. The interval has length $7H/6$ and for
bounded $H$ every $t$ works. For large $H$ the number
excluded is $O_l(HX^{-\sigma}+1)$. Each admissible $t$
gives $M/q+O(1)$ solutions. For the second bound $tm-1$
is positive of polynomial size, so has a bounded number
of divisors all of whose prime factors exceed $X^\sigma$.

Put
\[
      D_q(m)=\sum_{g\in\mathcal G}
            \sum_{\substack{n\sim N\\g\mid nm}} U_1(nm/g;q,1).
\]
The total subtracted average is $O(N/Q)$, by the same divisor
bound for $nm$ and $\ph(q)\asymp Q$. This is $o(\#\mathcal G)$
since $H/Q=X^{\nu-\theta}$. Hence
\begin{equation}\label{eq:Dgain}
     B_q(m)D_q(m)\ge\tfrac12\#\mathcal G\, B_q(m).
\end{equation}

\subsect{Choosing the signs simultaneously}
Take independent uniform signs $\varepsilon_q$ and set
\[
        \beta_m=\frac1{K\sqrt{H L_0}}
                       \sum_{q\in\mathcal Q}\varepsilon_q B_q(m)
                         \qquad(m\sim M)
\]
for a sufficiently large fixed $K$. With probability
$1-O(X^{-20})$ we have both
\[
 |\beta_m|\le1\quad(m\sim M),\qquad
 \ab{\sum_{\substack{m\sim M\\m\equiv a\bmod v}}\beta_m}
                     \ll M\sqrt{H/Q}\quad(1\le v\le 2M,\ a\bmod v).
\]
Indeed the sum of squares of the sign coefficients for
a single $m$ is $O(1/(K^2L_0))$ by \eqref{eq:Bbounds}.
For a progression it is $O(M^2 H/(Q K^2 L_0))$ by the first
bound there. For real $z_q$ we use
\[
       \PP\left(\left|\sum_q\varepsilon_q z_q\right|>t\right)
            \le 2\exp\left(-\frac{t^2}{2\sum_q z_q^2}\right)
\]
for $\sum z_q^2>0$, by $\cosh v\le\exp(v^2/2)$ and the
exponential moment bound. Sum the probabilities over $O(M^2)$
progressions. Larger moduli give at most one term. By
inclusion-exclusion a restriction $(m,d)=1$ costs at most
$\tau(d)$ since each extra divisibility gives another
progression or an empty set. This proves \eqref{eq:sw} on the
good event. The condition for $\alpha$ follows by counting.

The left side of \eqref{eq:Glower} dominates the signed
sum $\sum_q\varepsilon_q\sum_m\beta_m D_q(m)$. The expectation of the signed sum
by independence, \eqref{eq:Dgain} and \eqref{eq:Bbounds} is
\[
 \gg \frac{\#\mathcal G\,\#\mathcal Q\, MH}{Q K\sqrt{H L_0}}
       \gg \frac{X}{L_0^{k+l+1/2}}\sqrt{G/N}.
\]
Even on the discarded event its absolute value is $O(X^4)$
by counting. Thus some choice on the good event gives the
claimed lower bound.
\end{proof}

\Needspace{21\baselineskip}
\subsect{Why a projection is needed}
A small modulus already rules out a version of
\eqref{eq:polyunits} with the mean on each orbit and all
classes of gcd at most eight. Take the nonprincipal character
$\chi$ modulo three and let the two sequences be the restrictions
of $\chi(n)w(n)$ to their respective intervals, where
\[
           w(n)=\ind_{4\mid n}-\tfrac12\ind_{2\mid n}.
\]
In a reduced class modulo $v$ with $(n,d)=1$, the terms
vanish if $vd$ is even. Otherwise use inclusion-exclusion and
split modulo three. On each resulting progression of odd step,
$w$ has sum $O(1)$ on any interval. Thus both sequences satisfy
\eqref{eq:sw}.

Take $\ell=24$. Sum the two discrepancies for the classes
$8a$, $a=1,2$, with weights $\chi(a)$. The orbit means
cancel, leaving
\[
          \sum_{\substack{n\sim N,m\sim M\\8\mid nm}}
                   \alpha_n\beta_m\chi(nm/8) .
\]
For $nm$ coprime to three the character factor in this product
is $\chi(8)=-1$. The sum of $w(n)w(m)$ over all such pairs is
$O(1)$. On its support, imposing $8\mid nm$ deletes precisely
the pairs $2\parallel n$, $2\parallel m$, of weight $1/4$.
Each variable there has density $1/6$ after excluding multiples
of three. The displayed sum is $X/144+O(N+M)$, so at least one
of the two discrepancies has size $\gg X$.

\subsect{Acknowledgement}
I thank Runbo Li for suggesting that I investigate Type II
estimates from the exponent $1/7$ to just beyond $1/4$. His question
concerned moduli without the restrictions used here.

\subsect{Assistance and verification}
The accompanying file \texttt{Fibres.lean} proves selected finite
statements, including nonvanishing of the polynomial of
signed shifts in the quotient ring, a choice of factors under
given size bounds, and inequalities for the exponents.
The script \texttt{fibres\_checks.py} tests finite examples.
Neither file establishes the analytic estimates or verifies
the external inputs.

OpenAI Codex (GPT-6) provided substantial assistance with
the research, proofs, writing, bibliography, code and
internal reviews. The proofs are proposed arguments.
No part is claimed to have been verified and understood by a human.

\clearpage
\begingroup
\fontsize{10.35pt}{12.6pt}\selectfont

\endgroup

\end{document}